\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},pdftitle={Permuted Fourier matrices and finite order unitaries},pdfauthor={Teo Banica and Santiago Pineda Montoya}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\keepstatement}[1]{\AddToHook{env/#1/begin}{\samepage}}
\keepstatement{theorem}\keepstatement{proposition}\keepstatement{lemma}
\keepstatement{corollary}\keepstatement{definition}\keepstatement{example}
\keepstatement{question}\keepstatement{conjecture}
\keepstatement{introtheorem}\keepstatement{introcorollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}

\newcommand{\frontsection}[1]{\section*{#1}}
\tikzset{blocknode/.style={draw=black!65,rounded corners=1.5pt,line width=.48pt,
   text width=40mm,minimum height=12.5mm,inner sep=2.8pt,align=center,font=\small},
   goal/.style={blocknode,draw=black,line width=.85pt,fill=black!7},
   inputnode/.style={blocknode,draw=citeblue,dashed},
   leads/.style={-{Stealth[length=2mm]},line width=.6pt,draw=black!75}}
\title[Permuted Fourier matrices and finite order]{Permuted Fourier matrices and finite order unitaries}
\author{Teo Banica}
\author{Santiago Pineda Montoya}
\address{Santiago Pineda Montoya, Independent researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\date{December 26, 2026}
\begin{document}
\begin{abstract}
We study finite order unitaries obtained from the normalized Fourier matrix of prime size $p$ by permuting its columns and multiplying them by $p$th roots of unity. For affine permutations we compute the least Newton slope for every phase. At $11$ and $13$ we count all normalized solutions and determine their form. At $17$ any non-Clifford solution must lie in a free orbit of size $147\,968$. We exclude them for power permutations up to independent affine changes of the two coordinates, with arbitrary phases. For general permutations we exclude them when the phase exponent separates into two polynomials of degrees at most four, or at most five and two. The unrestricted case at $17$ remains open. Finally, we bound the probability that the least Newton slope lies near its maximum.
\end{abstract}
\maketitle
\begingroup
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\frontsection{Introduction}

Take the discrete Fourier transform on $\Z_{11}$, and interchange its columns $0,1$. The resulting unitary has infinite order. Now put the columns of the original transform in the order
\[
             0,\ 1,\ 8,\ 5,\ 9,\ 4,\ 7,\ 2,\ 6,\ 3,\ 10 .
\]
The fourth power is the identity. What is special about this list? It is the list of cubes modulo $11$. The same thing happens with the inverse permutation, given by the seventh powers.

From the point of view of Hadamard matrices, we have done very little. All $3$ matrices are equivalent after removing the normalization, and in fact there is just one equivalence class of Butson matrices of size $11$ with $11$th roots of unity as entries. From the point of view of the Fourier transform, we have changed the identification of the input and output coordinates. This identification matters as soon as we apply the transform a second time.

Let $p=2m+1\ge5$ be prime, and put $w=e^{2\pi i/p}$. We consider
\[
         H_{ij}=w^{i\sigma(j)+\tau(j)},\qquad U=\frac1{\sqrt p}H,
         \qquad i,j\in\F_p ,
\]
where $\sigma$ is a permutation and $\tau$ is a function on $\F_p$. We fix $\tau(0)=0$, which removes a scalar of order dividing $p$. We denote by $N_p$ the number of these pairs for which $U$ has finite order.

The problem goes back to \cite[Sections 7--8]{ct}. The $p^3(p-1)$ pairs with $\sigma$ affine and $\deg\tau\le2$ give the Clifford examples. At $5$ this is the whole list. At $7$ there are $3\,528$ further examples, called exotic. They come from a construction using the Legendre symbol, which gives no exotic examples at $11$ or $13$ \cite[Theorem 8.3]{ct}. The cubes and seventh powers at $11$ come from the separate criterion for power permutations \cite[Theorem 7.4]{ct}. What else can we obtain by allowing arbitrary permutations and arbitrary phases?

\begin{introtheorem}\label{introcounts}
Among the normalized pairs $(\sigma,\tau)$ over $\F_p$, the numbers giving finite order at $p=11,13$ are
\[
\begin{array}{c|rrr}
 p&\text{Clifford}&\text{Exotic}&N_p\\ \midrule
 11&13\,310&2\,420&15\,730\\
 13&26\,364&0&26\,364
\end{array}
\]
and all the exotic pairs at $11$ are given by
\[
 \sigma(j)=a(j+b)^d+c,\qquad
 \tau(j)=ab\big((j+b)^d-b^d\big)-cj ,
\]
with $a\in\F_{11}^{\times}$, $b,c\in\F_{11}$ and $d=3,7$. Of these, $220$ have order $4$ and $2\,200$ have order $44$.
\end{introtheorem}

The classification at $11$ is Theorem~\ref{eleven}. The count at $13$ follows from Theorem~\ref{thirteen}. The two periods in Theorem~\ref{introcounts} come from the transport formula in Theorem~\ref{transport}.

In general, take $1<d<p-1$ prime to $p-1$ and assume that $-1$ belongs to the subgroup generated by $-d$ in $\Z_{p-1}^{\times}$. If $r$ is the order of $-d$, the same formulas give period $\mathrm{lcm}(4,r)$ for $b=0$, and $p$ times this period for $b\ne0$. At $17$ there is no such $d$. We prove that any exotic pair at $17$ must have trivial stabilizer under affine changes of both coordinates and interchange of the axes. Thus
\[
                  N_{17}=78\,608+147\,968q
\]
for some integer $q\ge0$ by Theorem~\ref{seventeen}. Whether $q=0$ remains open.

Further restrictions on the individual members of an exotic orbit at $17$ are proved in Sections~\ref{sec:seventeen}--\ref{sec:search}. They concern the underlying permutation and the phase independently.
\begin{introtheorem}\label{intro17}
At $17$ every finite order solution in any of the following families is Clifford.
\begin{enumerate}
\item The permutation is $\sigma(x)=a(x+b)^d+c$ with $a\ne0$, $1\le d<16$ and $\gcd(d,16)=1$. The phase $\tau$ is arbitrary.
\item The permutation is arbitrary and $\tau=u(x)+v_0(\sigma(x))$ with both degrees at most four.
\item In the same representation one degree is at most five and the other is at most two.
\end{enumerate}
\end{introtheorem}
The first assertion uses the action on the two square classes. For the other two we compute higher residues of the characteristic coefficients, retaining the last column of the power basis when it contributes. This gives equations even when several consecutive mixed moment minors vanish. In the quartic search on nonaffine graphs, six distinct normalized pairs survive the minor and residue tests and the first two traces. They already occur in the quadratic case and all fail the third trace. See Theorems~\ref{power17}, \ref{cubic17}, \ref{edge} and \ref{fullquartic17}. For unrestricted phases the middle eigenvalue gives a separate condition of order $18$ whenever $\Delta_7\ne0$. On each regular graph the bound drops from $10\,644\,826\,896$ in Proposition~\ref{flag} to $74\,994\,752$ by Corollary~\ref{strongcount} and Theorem~\ref{fullquartic17}.

The arithmetic explanation for finite order is particularly simple. Normalize the valuation above $p$ by $v(w-1)=1$. The valuations of the eigenvalues of $H$ have average $m$, and finite order means that they are all equal to $m$. Let $s_1$ be the least of these valuations. In the case of an affine permutation we can compute it for every phase.

\begin{introtheorem}\label{introaff}
Let $p=2m+1\ge5$ be prime and $\sigma$ affine. Write $d_k$ for the degree of the polynomial of degree less than $p$ representing the function $\tau^k$, with $d_0=0$ and $\deg 0=-\infty$. Then
\[
               2(m-s_1)=\max_{0\le k\le m}(d_k-2k).
\]
In particular $U$ has finite order precisely when $\deg\tau\le2$. Otherwise $2(m-s_1)\ge[(p-1)/3]$, with equality for every cubic phase.
\end{introtheorem}

The slope formula is proved in Theorem~\ref{affine}. It also makes it possible to count symmetric matrices. In the symmetric case the permutation that remains after simultaneous reindexing is affine.

Let $B(p,p)$ denote the set of complex Hadamard matrices of size $p$ with entries in the group $\mu_p$ of $p$th roots of unity. Write $\mathcal B_p$ for the Fourier equivalence class in $B(p,p)$. We count matrices with their rows and columns labelled. By Hirasaka, Kim and Mizoguchi \cite{hkm}, $\mathcal B_p=B(p,p)$ for $p\le17$.

\begin{introcorollary}\label{introbut}
For every prime $p\ge5$ the numbers of labelled matrices $K$ and of those with $K/\sqrt p$ of finite order are
\[
\begin{array}{l|cc}
 &\text{All matrices}&\text{Finite order}\\ \midrule
 \mathcal B_p &(p-2)!\,p!\,p^{2p-2}&(p-2)!\,p^{p-1}N_p\\
 \text{Symmetric in }\mathcal B_p &(p-1)!\,p^p&p!\,p^2
\end{array}
\]
\end{introcorollary}
The two rows are proved in Propositions~\ref{labelled} and~\ref{sym}. A different restriction is to require a common row and column sum. The companion paper \cite[Theorem~A and Corollary~2.3]{second} treats that restriction, including the symmetric matrices satisfying it. The count above distinguishes labelings even when they represent equivalent Hadamard matrices.

Finally we ask how frequently the Newton polygon comes close to the straight line of slope $m$. The lower bounds for the polygon were studied in \cite{newton}. Here we work at the other end of the range. The trace alone leaves a proportion asymptotic to $(p-1)!/p^{p-1}$. On most of these matrices the diagonal exponents form a second permutation. We use both permutations to obtain the following estimate.

\begin{introtheorem}\label{introprob}
For $p=2m+1$ prime let $s_1$ be the smallest Newton slope of $H$, with $v(w-1)=1$. Choose $\sigma$ and $\tau$ independently and uniformly with $\tau(0)=0$. For fixed $0<c<1/\sqrt2$ and $0\le\eta<(\log 2)/4$ we have
\[
 \Pr(s_1\ge m-j)\le \exp\big(-p-c\sqrt{p\log p\log\log p}\big)
\]
for all sufficiently large primes $p$, uniformly over integers $0\le j\le\eta p/\log p$.
\end{introtheorem}

For $j=0$ this probability is $N_p/(p!\,p^{p-1})$. All logarithms are natural. Theorem~\ref{rarity} gives the estimate, using the mixed moment comparison of \cite[Proposition~7.1]{newton}.

\frontsection{Proof strategy and dependencies}

The valuation criterion in Proposition~\ref{period} has two uses. For a given pair it produces exact tests, starting with the diagonal and closed walks of length two. For a random pair it gives necessary conditions on a succession of moment matrices. These two uses lead to different ways of estimating $N_p$.

\begin{center}
\begin{tikzpicture}
\node[blocknode] (a) at (0,0) {Traces and orbits\\\ref{patterns}, \ref{bins}, \ref{orbit}};
\node[blocknode] (b) at (5.2,0) {Counts at $11,13$\\\ref{eleven}, \ref{thirteen}};
\node[goal] (c) at (10.4,0) {Theorem~\ref{introcounts}\\Classification};
\node[blocknode] (d) at (0,-1.81) {Separated phases\\\ref{sepres}, \ref{edge}};
\node[blocknode] (e) at (5.2,-1.81) {Power and degree tests\\\ref{power17}, \ref{cubic17}, \ref{fullquartic17}};
\node[goal] (f) at (10.4,-1.81) {Theorem~\ref{intro17}\\Exclusion at $17$};
\node[blocknode] (g) at (0,-3.62) {Phase degrees\\\ref{affine}, \ref{gap}};
\node[goal] (h) at (5.2,-3.62) {Theorem~\ref{introaff}\\Affine slope};
\node[goal] (i) at (10.4,-3.62) {Corollary~\ref{introbut}\\Labelled counts\\\ref{labelled}, \ref{sym}};
\node[inputnode] (j) at (0,-5.43) {Moment comparison\\\cite[Prop.~7.1]{newton}};
\node[blocknode] (k) at (5.2,-5.43) {Random permutations\\\ref{mixed}, \ref{uniform}};
\node[goal] (l) at (10.4,-5.43) {Theorem~\ref{introprob}\\Rarity via \ref{rarity}};
\foreach \a/\b in {a/b,b/c,d/e,e/f,g/h,h/i,j/k,k/l}
 \draw[leads] (\a)--(\b);
\end{tikzpicture}
\end{center}
\noindent The shaded boxes mark the principal conclusions. A dashed border indicates an external input. The numbers in the boxes refer to the detailed results.

For $13$, the bordered determinants in Lemma~\ref{border} make it possible to select phases before the final trace tests. At $17$, Theorem~\ref{seventeen} first restricts the orbit of a possible exception. The higher residues of Section~\ref{sec:residues} sharpen the bounds for regular graphs. Section~\ref{sec:search} treats separated phases without imposing regularity. The numerical classifications use exact enumerations. The affine slope formula and the probability estimate are independent of them.

\section{The finite order problem}\label{sec:problem}

One way to obtain a Hadamard matrix of finite order after normalization is to prescribe its minimal polynomial. Egan, \'O Cath\'ain and Swartz \cite{eos} construct examples with cyclotomic minimal polynomial. Here we start with the Fourier matrix $F_p$ and vary the representative of its Hadamard equivalence class. Why is it enough to permute the columns and multiply them by phases?

Indeed, let $L,R$ be products of permutation and diagonal unitary matrices. Then
\[
                         L^{-1}(L F_p R)L=F_p R L.
\]
Thus we can move all the operations to the right by a similarity. If the phases belong to $\mu_p$, this remains true after the move.

\begin{definition}\label{normalized}
For a prime $p=2m+1\ge5$ let $F_p=(w^{ij})_{i,j\in\F_p}$, where $w=e^{2\pi i/p}$. We consider
\[
 H=F_pPD,\qquad P \xi_j=\xi_{\sigma(j)},\qquad D \xi_j=w^{\tau(j)}\xi_j,
\]
where $(\xi_j)$ is the standard basis, $\sigma$ permutes $\F_p$ and $\tau:\F_p\to\F_p$. We call the pair normalized when $\tau(0)=0$, and we call the order of $U=H/\sqrt p$ its period.
\end{definition}

The first row of $H$ determines $\tau$, and dividing the second row by the first gives $\sigma$. Thus there are exactly $p!\,p^{p-1}$ normalized matrices. Each belongs to the Butson class $B(p,p)$, since $HH^*=pI$ and all the entries are $p$th roots of unity.

Here is one reason to begin with the $p$th roots of unity. Write $B(p,l)$ for the matrices of Butson \cite{but}, namely the complex Hadamard matrices of size $p$ with entries in $\mu_l$. Finite order imposes a condition on $l$ alone.

\begin{proposition}\label{level}
If $p$ is an odd prime, $K\in B(p,l)$ and $K/\sqrt p$ has finite order, then $p$ divides $l$.
\end{proposition}
\begin{proof}
Suppose $p$ does not divide $l$. The polynomial $X^l-1$ is separable modulo $p$. Hence the cyclotomic polynomial of order $l$ has discriminant prime to $p$, and $p$ is unramified in $\Q(\mu_l)$. At a prime above $p$, take the valuation $v_0$ with $v_0(p)=1$. This valuation is integer valued on the nonzero elements of $\Q(\mu_l)$. If $(K/\sqrt p)^n=I$, taking determinants and squaring gives
\[
                     (\det K)^{2n}=p^{pn}.
\]
Thus $v_0(\det K)=p/2$, a contradiction.
\end{proof}

One can then ask when dephasing brings the entries down to $\mu_p$. By \cite[Section 1]{prime}, for a Butson matrix $K$ of prime size $p$ the entrywise power $(K_{ij}^p)$ is either Hadamard or of rank $1$. The latter case occurs exactly when $K$ is equivalent to a member of $B(p,p)$. In particular, if just one quotient of distinct rows or columns consists of all $p$th roots of unity up to rotation, the corresponding rows or columns of the entrywise power are proportional. This places us in the rank $1$ case.

We concentrate on $B(p,p)$ itself. The usual equivalence allows arbitrary permutations and phase changes of the rows and columns. Denote by $\mathcal B_p$ the matrices in $B(p,p)$ equivalent to $F_p$. For $p\le17$ the theorem of Hirasaka, Kim and Mizoguchi \cite{hkm} gives $\mathcal B_p=B(p,p)$. For larger primes we make no such assumption.

At $11$ one can see the uniqueness directly in the completion problem of \cite[Section 2]{report}. Starting with the rows $1,w^j$, there are $3\,441$ possibilities for an additional dephased row, and only the $9$ Fourier rows can occur in a full completion. The row $w^{j^3}$ is not even a candidate, since $j^3-j$ vanishes at $0,1,-1$. In the example of the Introduction we permute the columns of the entire matrix. This is precisely the freedom that we must retain when counting matrices of finite order.

\begin{proposition}\label{labelled}
For any prime $p\ge5$, there are $(p-2)!\,p!\,p^{2p-2}$ labelled matrices in $\mathcal B_p$. Exactly
\[
                       (p-2)!\,p^{p-1}N_p
\]
of them have finite order after division by $\sqrt p$.
\end{proposition}
\begin{proof}
Every such matrix has a unique expression
\[
 K_{ij}=w^{A_i+x_i y_j+B_j},\qquad x_0=y_0=A_0=0,\quad x_1=1 ,
\]
where $x,y$ permute the field. Indeed the products of the row and column multipliers belong to $\mu_p$, so we can take the multipliers themselves in $\mu_p$. Translate the coordinates, absorb the linear terms into $A,B$ and rescale $x,y$ inversely. For uniqueness, the first row and column determine $B,A$. Taking the rectangular difference of exponents with row and column $0$ gives $x_i y_j$, which recovers $y$ at $i=1$ and then $x$. Counting gives $(p-2)!(p-1)!\,p^{2p-1}$ matrices.

Simultaneously reindex by $x$ and conjugate away the row phases. We obtain the permutation $\sigma=y\circ x^{-1}$ fixing $0$ and the phase $(A+B)\circ x^{-1}$. For fixed $x,A$ the choices of $y,B$ give all such pairs once. Among normalized pairs of finite order exactly $N_p/p$ have $\sigma(0)=0$, since conjugation by $diag(w^{ci})$ adds $c$ to $\sigma$ and subtracts $cj$ from $\tau(j)$. Restoring the constant phase gives $N_p$ choices. There are $(p-2)!\,p^{p-1}$ choices of $x,A$.
\end{proof}

Thus the probability of finite order in $\mathcal B_p$ is exactly $N_p/(p!\,p^{p-1})$. From now on all powers of matrices are ordinary matrix powers.

We recall the arithmetic test of \cite[Section 4]{ct}. Put $\pi=w-1$. The polynomial $((1+X)^p-1)/X$ is Eisenstein at $p$. Hence $\Q(w)$ has a unique prime above $p$, with uniformizer $\pi$, and the corresponding valuation satisfies $v(p)=p-1=2m$ when $v(\pi)=1$. We set $v(0)=+\infty$ and extend $v$ to an algebraic closure. We write $a=b\ (c)$ for a congruence modulo $c$, and $[x]$ for the integer part of $x$.

Write
\[
 \det(I-zH)=\sum_{k=0}^p(-1)^ke_k z^k,\qquad t_k=Tr(H^k).
\]
Thus $e_k$ is the $k$th elementary symmetric function of the eigenvalues. The lower convex hull of the points $(k,v(e_k))$ with $e_k\ne0$ is the Newton polygon. Its slopes, with horizontal multiplicities, are the valuations of the eigenvalues $\lambda_1,\ldots,\lambda_p$ in increasing order. Indeed $e_k$ is a sum of products of $k$ eigenvalues. The least possible valuation in this sum is attained by a unique product whenever there is a gap after the $k$th valuation.

\begin{proposition}\label{period}
For $H=F_pPD$ and $U=H/\sqrt p$ as above the following conditions are equivalent.
\begin{enumerate}
\item The matrix $U$ has finite order.
\item The Newton polygon of $H$ is a line of slope $m$.
\item We have $v(e_k)\ge km$ for $1\le k\le m$.
\item We have $v(t_k)\ge km$ for $1\le k\le m$.
\end{enumerate}
\end{proposition}
\begin{proof}
If $U$ has finite order, then each $\lambda_i/\sqrt p$ is a root of unity, giving (2). Conversely, (2) makes these quotients integral at every prime above $p$. Indeed the multiset of valuations is the same at each such prime, by uniqueness on $\Q(w)$ and the characteristic polynomial. Away from $p$ integrality follows from the monic polynomial for the $\lambda_i$ and the fact that $\sqrt p$ is a unit there.

Every complex embedding takes $H$ to a complex Hadamard matrix of size $p$. Thus every conjugate of each $\lambda_i/\sqrt p$ has absolute value $1$. By Kronecker's theorem \cite{kro} these numbers are roots of unity. Since $U$ is unitary, this gives (1).

Next $H^{-1}=H^*/p$, so taking complementary products gives
\[
 e_{p-k}=\det(H)\,p^{-k}\bar e_k,\qquad
 v(e_{p-k})=v(e_k)+(p-2k)m.
\]
Here complex conjugation preserves $v$ on $\Q(w)$ and $|\det H|^2=p^p$. In particular the endpoint has height $pm$, and the inequalities in (3) give all the remaining ones by reflection. This proves the equivalence with (2). Finally the Newton identities
\[
 k e_k=\sum_{\ell=1}^k(-1)^{\ell-1}e_{k-\ell}t_\ell
\]
give (3) and (4) from one another by induction, since $1,\ldots,m$ are units at $p$.
\end{proof}

We call $H$ supersingular when these conditions hold. Let us first count the examples coming from the Clifford group. Write $X \xi_j=\xi_{j+1}$ and $Z \xi_j=w^j\xi_j$. By definition, a Clifford unitary normalizes the group generated by $X,Z$.

\begin{proposition}\label{cliff}
The matrix $U$ is Clifford precisely when
\[
 \sigma(j)=aj+c,\qquad \tau(j)=uj^2+zj
\]
for some $a\in\F_p^\times$ and $c,u,z\in\F_p$, assuming normalization. All $p^3(p-1)$ such matrices have finite order.
\end{proposition}
\begin{proof}
The normalized Fourier matrix interchanges $X$ and $Z$ up to inversion. It therefore suffices to test $PD$. Conjugating $Z$ gives a diagonal with entries $w^{\sigma^{-1}(j)}$, so $\sigma^{-1}$ must be affine. Conversely any affine permutation normalizes the group, as is seen on $X,Z$. Finally $DXD^{-1}$ sends $\xi_j$ to $w^{\tau(j+1)-\tau(j)}\xi_{j+1}$. The first difference is affine precisely when $\tau$ is quadratic or of lower degree, since $2$ is invertible.

The group generated by $X,Z$ consists of the $p^3$ elements $w^k X^i Z^j$. A power of a Clifford unitary commutes with them all and hence is scalar, by first commuting with $Z$ and then with $X$. For our $U$ the determinant is a root of unity, since the normalized Fourier matrix has order $4$ and the other two factors have finite order. Thus the scalar is a root of unity as well. Counting the parameters proves the assertion.
\end{proof}

Following \cite{ct}, we call a normalized pair exotic when $U$ has finite order and is not Clifford. Throughout, $N_p$ counts all normalized pairs giving finite order, including the Clifford ones.

\section{Power permutations}\label{sec:powers}

Take $n=p-1$ and let $d$ be prime to $n$, with $1\le d<n$. Write $r$ for the order of $-d$ in $\Z_n^\times$. The criterion in \cite[Theorem 7.4]{ct} concerns the matrix
\[
 V_{a,d}=\frac1{\sqrt p}(w^{aij^d})_{i,j\in\F_p},
 \qquad a\in\F_p^\times.
\]
For $a=1$ the criterion is $-1\in\langle-d\rangle$. We will need the sufficient direction, which we give together with a computation of the exact period for every $a$.

\begin{theorem}\label{exact}
Assume that $-1\in\langle-d\rangle$ modulo $p-1$. The order of $V_{a,d}$ is
\[
 o_d={\rm lcm}(4,r)
\]
independently of the nonzero coefficient $a$.
\end{theorem}
\begin{proof}
The vectors $\xi_0$ and $p^{-1/2}(1,\ldots,1)^t$ are interchanged by $V_{a,d}$. Their orthogonal complement has as a basis the nontrivial multiplicative characters of $\F_p^\times$, extended by $0$ at the origin.

Set $h=d^{-1}$ modulo $n$. On a character $\chi$ in this basis the change of variable $y=j^d$ gives
\[
 V_{a,d}\chi=g_a(\chi^h)\chi^{-h},\qquad
 g_a(\psi)=\frac{1}{\sqrt p}\sum_{y\ne0}\psi(y)w^{ay}.
\]
Indeed the component at $i=0$ vanishes, and at $i\ne0$ we can absorb $i$ into $y$. For any nontrivial $\psi$, unitarity gives $|g_a(\psi)|=1$. Conjugating the sum and replacing $y$ by $-y$ gives
\[
 g_a(\psi)g_a(\psi^{-1})=\psi(-1).
\]
The permutation of the characters has order $r$, as is seen by starting with a character of order $n$. Thus the period is a multiple of $r$.

Since $-1$ is the unique involution in the cyclic group generated by $-h$, we have $(-h)^{r/2}=-1$. In the product of the $r$ successive factors $g_a$ the characters in the second half are the inverses of those in the first half, even on the shorter orbits. All exponents are odd, so
\[
 V_{a,d}^{\,r}\chi=\chi(-1)^{r/2}\chi.
\]
This power is the identity on the initial plane as well. If $4$ divides $r$ the period is $r$. Otherwise a character of order $n$ gives the sign $-1$, and the period is $2r$.
\end{proof}

For example, at $p=11$ both $-3$ and $-7$ have order $4$ modulo $10$, with square $-1$. The two associated Fourier transforms have order $4$, just like the ordinary one. Their translates can have much larger order.

\begin{theorem}\label{transport}
Let $\mathcal D_p$ consist of the integers $1<d<p-1$ prime to $p-1$ with $-1\in\langle-d\rangle$ modulo $p-1$. For any such $d$ put
\[
 \sigma(j)=a(j+b)^d+c,\qquad
 \tau(j)=ab\big((j+b)^d-b^d\big)-cj
\]
with $a\ne0$ and $b,c$ arbitrary in $\F_p$. This gives $p(p-1)$ normalized exotic examples of period $o_d$ and $p(p-1)^2$ of period $po_d$ for each $d$. All the resulting matrices are distinct.
\end{theorem}
\begin{proof}
Reindex $V_{a,d}$ by adding $b$ to both indices and conjugate by the diagonal with entries $w^{ci}$. The exponent in the new matrix is
\[
 a(i+b)(j+b)^d+c(i-j)=i\sigma(j)+\tau(j)+ab^{d+1}.
\]
Thus $U$ is similar to $w^{-ab^{d+1}}V_{a,d}$. The scalar is $1$ when $b=0$ and has order $p$ otherwise. Since $r$ divides the order of $\Z_{p-1}^{\times}$, we have $p\nmid o_d$. The scalar and the original matrix commute and have coprime orders. Multiplying their orders and counting the choices of parameters proves the period formulas.

The polynomial of degree less than $p$ representing $\sigma$ is unique. Its degree gives $d$, its first two coefficients in descending order give $a,b$, and its constant term then gives $c$. These permutations are nonaffine, so Proposition~\ref{cliff} finishes the proof.
\end{proof}

Together with the Clifford examples this gives $N_p\ge p^3(p-1)+p^2(p-1)\#\mathcal D_p$. We will obtain equality at $5,11,13$ in Sections~\ref{sec:eleven} and~\ref{sec:thirteen}. The size of the second term may also be read off from the group of units, without testing the powers of its elements one by one.

\begin{proposition}\label{countd}
Write $\Z_{p-1}^{\times}=G_2\times G_o$, where $G_2$ is the $2$-primary part and $G_o$ has odd order. Write $z$ for $-1$ in $G_2$, and $G_2[k]=\{x\in G_2:x^k=1\}$. Then
\[
 1+\#\mathcal D_p=\#G_o\sum_{\substack{i\ge0\\z\in G_2^{\,2^i}}}\#G_2[2^i],
\]
where $G_2^{\,k}$ is the image of the $k$th power map.
\end{proposition}
\begin{proof}
Count the elements $-d$, allowing $d=1$. An element $(x,y)$ generates a subgroup containing $-1$ precisely when $\langle x\rangle$ contains $z$. Indeed the two component orders are coprime. If $x$ has order $2^{i+1}$ this amounts to $x^{2^i}=z$. Conversely the equation itself forces that order. Each nonempty fiber of the power map has the size of its kernel, and $y$ is arbitrary.
\end{proof}

When $4\mid p-1$, reduction modulo $4$ shows that $z$ is not a square, so $\#\mathcal D_p=\#G_o-1$. We can also use elements of order $3$ to obtain examples.

\begin{corollary}\label{infinite}
For every prime $p$ with $p=1\ (9)$ there are at least $2p^2(p-1)$ exotic examples, and there are infinitely many such primes.
\end{corollary}
\begin{proof}
Write $p-1=3^a h$ with $a\ge2$ and $3\nmid h$. Choose $d=1+3^{a-1}$ modulo $3^a$ and $d=1$ modulo $h$. This unit has order $3$, so $(-d)^3=-1$, and the inverse of $d$ gives a second exponent. Apply Theorem~\ref{transport}.

For infinitude take a positive multiple $x$ of $3$ and of any prescribed finite list of primes. Any prime factor of $x^6+x^3+1$ is outside the list and gives $x$ order $9$, since $x^3=1$ modulo that prime would force it to be $3$.
\end{proof}

\section{Affine permutations and symmetric matrices}\label{sec:aff}

Suppose that we leave the columns of the Fourier matrix in their original order. Can we obtain an exotic example just by multiplying them by $p$th roots of unity? The answer is negative. In fact we can read off the smallest slope from the degrees of the powers of the phase.

For a function $f$ on $\F_p$, write $\deg f$ for the degree of its representative of degree less than $p$, with $\deg 0=-\infty$. Thus in computing $\deg f^k$ we reduce the power modulo $X^p-X$. Put $s_1=\min_i v(\lambda_i)$ for the eigenvalues of $H$, as in Section~\ref{sec:problem}.

\begin{theorem}\label{affine}
Suppose $\sigma(j)=aj+c$ with $a\ne0$. Then
\[
 2(m-s_1)=\max_{0\le k\le m}\big(\deg\tau^k-2k\big),
\]
where $\tau^0=1$. In particular $H/\sqrt p$ has finite order if and only if $\deg\tau\le2$.
\end{theorem}
\begin{proof}
Conjugation by the diagonal with entries $w^{ci}$, with the inverse on the left, removes $c$ and adds $cj$ to the phase. Take $w^a$ as the primitive root and divide the phase by $a$. The valuation is unchanged. The maximum in the statement is also unchanged on replacing $\tau$ by a nonzero multiple of $\tau$ plus an affine function. Indeed a term involving $\tau^\ell$ in the new $k$th power has degree at most $\deg\tau^\ell+k-\ell$, and we can make the inverse substitution. We may therefore take $\sigma(j)=j$.

The point is to make the row and column indices enter with equal weights. Put
\[
 t=\sum_{k=1}^{p-2}(-1)^{k-1}\frac{\pi^k}{k},\quad
 \rho^2=t,\quad V=(i^a)_{0\le i,a<p},\quad S=V\,diag(\rho^a).
\]
Here we work in a finite extension containing $\rho$, with $v(\rho)=1/2$. We use integer representatives and $0^0=1$. The inverse of $V$ is integral at $p$ by the Vandermonde determinant. Comparing coefficients through degree $p-2$ in the formal identity
\[
             \exp(ij\log(1+X))=(1+X)^{ij}
\]
involves only denominators prime to $p$. Hence $F_p=V\,diag(t^a/a!)V^t$ up to an entrywise error of valuation at least $p-1$. The term $a=p-1$ already has this valuation.

Put $M_r=\sum_i i^r w^{\tau(i)}$. Multiplication by the phase matrix followed by conjugation gives
\[
 (S^{-1}HS)_{ab}=\frac{\rho^{a+b}}{a!}M_{a+b}+E_{ab},
 \qquad v(E_{ab})\ge p-1+(b-a)/2\ge m .
\]
We claim that
\[
                 s_1=h,\qquad
 h=\min_{0\le r\le 2p-2}\big(r/2+v(M_r)\big).
\]
Indeed $M_{p-1}$ is a unit, so $h\le m$. Dividing the conjugated matrix by $\rho^{2h}$ makes it integral, whence $s_1\ge h$. If $h=m$, equality follows from the average slope. Otherwise take the largest minimizing $r$, necessarily less than $p-1$. Reduce the divided matrix modulo the maximal ideal. The entries with $a+b>r$ vanish and every entry with $a+b=r$ is nonzero. Thus the first $r+1$ rows and columns form a square invertible by its antidiagonal, and all other entries vanish. The reduction has a nonzero eigenvalue over the algebraic closure of the residue field. Some eigenvalue before reduction must therefore be a unit, proving the claim.

To compute $h$, let $D_k$ be the degree of the function $\binom{\tau}{k}$ over $\F_p$. In $M_r$ the coefficient of $\pi^k$ in the binomial expansion reduces to
\[
                \sum_{i\in\F_p} i^r\binom{\tau(i)}k .
\]
For a nonzero function this vanishes for $r<p-1-D_k$ and equals minus its leading coefficient at $r=p-1-D_k$, by the sums of powers in $\F_p$. Terms with $k>m$ cannot lower $h$. For $k\le m$ a coefficient divisible by $p$ contributes valuation at least $2m$, and the first coefficient prime to $p$ cannot cancel. Consequently
\[
           h=\min_{0\le k\le m}\left(k+\frac{p-1-D_k}{2}\right),
\]
ignoring zero functions. The triangular change between the functions $\binom{\tau}{k}$ and $\tau^k$ is invertible in this range. Each direction uses only indices $\ell\le k$, so the maximum of $D_k-2k$ is the maximum of $\deg\tau^k-2k$.

For $\deg\tau\le2$ the maximum is zero. For $\deg\tau>2$ the term $k=1$ is positive. Proposition~\ref{period} now gives the last assertion.
\end{proof}

For affine permutations the term $k=1$ decides finite order, but higher powers show that even a cubic phase moves the polygon a considerable distance.

\begin{corollary}\label{gap}
For affine $\sigma$ and $\deg\tau>2$ we have
\[
                   2(m-s_1)\ge[(p-1)/3],
\]
with equality for every phase of degree $3$.
\end{corollary}
\begin{proof}
Set $n=p-1$, $d=\deg\tau$ and $q=[n/d]$. The power $\tau^q$ has degree $qd$ without reduction, so the gap is at least $q(d-2)$. For $d\ge4$ we have $n<(q+1)d\le3(q(d-2)+1)$, giving the assertion. For $d=3$ we have $\deg\tau^k-2k\le\min(k,n-2k)\le[n/3]$ for every $k$, with equality at $q$.
\end{proof}

This proves Theorem~\ref{introaff}. At $11$ we can now compare two very similar operations. Cubing the column labels gives period $4$, whereas multiplying column $j$ by $w^{j^3}$ gives $s_1=7/2$ and infinite order.

For $p\ge11$ equality in Corollary~\ref{gap} characterizes the cubics among the phases of degree greater than $2$. Indeed, for $d\ge4$ and $q\ge2$ we have $(q+1)d\le3q(d-2)$, and for $q=1$ the same inequality holds since $n\ge10$ forces $d\ge6$. Thus $n<3q(d-2)$. In particular, for a fixed affine permutation, exactly $(p-1)p^2$ normalized phases attain the largest possible value of $s_1$ below $m$.

\begin{example}\label{affine11}
At $11$ the first slope for an affine permutation has the following distribution by degree. We put $g=2(5-s_1)$.
\begin{center}
\begin{tabular}{c|ccccccccc}
\toprule
$\deg\tau$ & $\le2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$\\
\midrule
$g$ & $0$ & $3$ & $4$ & $6$ & $4,5,6$ & $5,6$ & $6$ & $7$ & $8$\\
\bottomrule
\end{tabular}
\end{center}
The columns for degrees $6$ and $7$ show why the degree of $\tau$ alone does not always determine $s_1$.
\end{example}
\begin{proof}
The terms with $k\ge3$ contribute at most $4$. For degree $3$ use Corollary~\ref{gap}, and for degrees $4,5$ use the unreduced square. From degree $8$ on, the term $k=1$ suffices. For degree $6$ write $\tau(X)=\sum a_j X^j$. The coefficients at degrees $10,9$ of the reduced square are
\[
                2a_6a_4+a_5^2,\qquad 2a_6a_3+2a_5a_4 .
\]
They can be prescribed independently by varying $a_4,a_3$. Thus the proportions with $g=4,5,6$ are $1/121,10/121,110/121$, respectively. For degree $7$ the coefficient at degree $10$ is $2a_7a_3+2a_6a_4+a_5^2$. Its vanishing gives $g=5$ with proportion $1/11$, and otherwise $g=6$.
\end{proof}

We can now count all the symmetric matrices of finite order in the Fourier class. Symmetry here means $K^t=K$.

\begin{proposition}\label{sym}
There are $(p-1)!\,p^p$ symmetric matrices $K\in\mathcal B_p$. Of these, exactly $p!\,p^2$ have finite order after division by $\sqrt p$.
\end{proposition}
\begin{proof}
In the coordinates of Proposition~\ref{labelled}, symmetry gives $x_i y_j=x_j y_i$ by taking rectangular differences. Thus $y_i=a x_i$ with $a\ne0$, and $A_i-B_i$ is constant. Since $2$ is invertible we obtain the unique expression
\[
              K_{ij}=w^{a x_i x_j+f(x_i)+f(x_j)},\qquad x_0=0,\quad x_1=1.
\]
There are $(p-2)!$ choices of $x$, $p-1$ choices of $a$ and $p^p$ choices of $f$. After reindexing by $x$ and moving the row phases to the columns by similarity we have permutation $j\mapsto aj$ and phase $2f$. By Theorem~\ref{affine} exactly the $p^3$ polynomials of degree at most $2$ work.
\end{proof}

Together with Proposition~\ref{labelled}, this proves Corollary~\ref{introbut}.

\section{The first two traces}\label{sec:two}

We now allow an arbitrary permutation and look for the phases giving finite order. The simplest test in Proposition~\ref{period} involves only the diagonal. Put
\[
 b_i=i\sigma(i)+\tau(i),\qquad Tr(H)=\sum_{i\in\F_p}w^{b_i}.
\]
For fixed $\sigma$ the correspondence $\tau\leftrightarrow b$ is a bijection, with $\tau(0)=0$ corresponding to $b_0=0$. We first explain the trace condition at an arbitrary height.

\begin{lemma}\label{split}
Let $1\le t\le m$ and $F(X)=\prod_i(X-b_i)$ in $\F_p[X]$. Then
\[
 v(Tr(H))\ge t\quad\Longleftrightarrow\quad \deg(F-X^p)\le p-t,
\]
with the zero polynomial allowed on the right.
\end{lemma}
\begin{proof}
Take representatives $0,\ldots,p-1$ of the $b_i$ and expand $(1+\pi)^{b_i}$. Since $t<p-1=v(p)$ the test amounts to
\[
 \sum_i\binom{b_i}{k}=0\quad\text{in }\F_p,\qquad 0\le k<t.
\]
Indeed the first coefficient prime to $p$, if any in this range, gives the valuation. The condition for $k=0$ is automatic. Changing from binomials to powers, we obtain the vanishing of the first $t-1$ positive power sums of the $b_i$. By Newton's identities these are precisely the conditions on the coefficients of $F$.
\end{proof}

At $t=m$ we are in the boundary case of R\'edei's classification of lacunary polynomials \cite{redei}. See Alon \cite[Theorem 7.2]{alon} for the statement when $p>7$. We give the short prime field argument, which covers $5$ and $7$ too. Write $R_+$ for the set of nonzero squares and $R_-$ for the set of nonsquares in $\F_p$.

\begin{theorem}\label{patterns}
The condition $v(Tr(H))\ge m$ holds precisely for the following multisets of diagonal exponents, up to a common translation.
\begin{center}
\begin{tabular}{cll}
\toprule
Type & Multiplicities & Number\\
\midrule
$0$ & $0$ repeated $p$ times & $1$\\
$1$ & Each field element once & $(p-1)!$\\
$2$ & $0$ once, each member of $R_\pm$ twice & $2p!/2^m$\\
$3$ & $0$ repeated $m+1$ times, each member of $R_\pm$ once & $2p!/(m+1)!$\\
\bottomrule
\end{tabular}
\end{center}
The last column counts ordered diagonals with $b_0=0$ for fixed $\sigma$, allowing either sign in the last two rows.
\end{theorem}
\begin{proof}
Write $F=X^p+g$ with $\deg g\le m+1$. The cases of constant $g$ and $g=-X$ give the first two rows. Otherwise put $h=X+g$. Every root of $F$ belongs to $\F_p$ and is a root of $h$. At a root of multiplicity $u$ the derivative $F'=g'$ vanishes to order at least $u-1$. Thus
\[
 F\mid h(h'-1).
\]
The right hand side is nonzero and has degree at most $2m+1=p$. Consequently $h$ has degree $m+1$, and with $a$ its leading coefficient we have
\[
 h(h'-1)=(m+1)a^2(X^p-X+h).
\]

Since $X^p-X$ is invariant under translation by field elements, we can translate to kill the coefficient of $X^m$ in $h$. Compare the coefficients of $X^{m+j}$ for $j=m-1,\ldots,2$ in descending order. We get
\[
 a(m+1+j)[X^j]h=0.
\]
Indeed any other product at this degree uses an intermediate coefficient already eliminated. All the indicated multipliers are nonzero. The coefficient of $X^m$ now gives $h(0)=0$, since $m\ge2$.

We have obtained $F=X((X^m)^2+aX^m+c)$ for some $c\in\F_p$. Every root of the quadratic in $X^m$ belongs to $\{0,1,-1\}$, because $F$ splits over $\F_p$. The sum of the two roots is nonzero. Thus they are either twice the same nonzero sign or zero and one sign. In other words, the two possibilities are
\[
 X(X^m-\varepsilon)^2,\qquad X^{m+1}(X^m-\varepsilon),
 \qquad \varepsilon=\pm1.
\]
These give the last two rows, and conversely each of the four rows satisfies the degree condition in Lemma~\ref{split}.

In the last two rows the center has a unique multiplicity. There are $p$ choices of center and $2$ choices of sign. After ordering each multiset divide the total by $p$, since every ordered diagonal has a unique translate with $b_0=0$. The first two counts are immediate.
\end{proof}

For the ordinary Fourier matrix the exponents are $i^2$, hence of type $2$. Interchanging columns $i,j$ replaces $i^2+j^2$ by $2ij$ in the first power sum, changing it by $-(i-j)^2$. For the transposition $(0,1)$ of the Introduction the trace itself changes by $1-w$. More generally a nonzero first power sum of the $b_i$ gives $v(Tr(H))=1$, which excludes finite order for $p\ge5$.

\subsection*{The second coefficient}

A diagonal satisfying the trace test can occur with any permutation $\sigma$. We need a test involving both the diagonal and the permutation. The first such test is particularly simple because the required valuation of $e_2$ is $2m=v(p)$.

\begin{proposition}\label{bins}
Set $D_{ij}=(i-j)(\sigma(i)-\sigma(j))$. For each $s\in\F_p$ form the signed count
\[
 c_s=\#\{i<j:b_i+b_j=s\}-\#\{i<j:b_i+b_j-D_{ij}=s\}.
\]
Then $v(e_2)\ge2m$ precisely when all the $c_s$ are congruent modulo $p$.
\end{proposition}
\begin{proof}
The principal minor on rows $i,j$ is $w^{b_i+b_j}-w^{b_i+b_j-D_{ij}}$. Hence $e_2=\sum_s c_sw^s$. The desired condition is divisibility by $p$ in $\Z[w]$, since $(p)=(\pi^{p-1})$. Eliminate $w^{p-1}$ by $1+w+\cdots+w^{p-1}=0$. The coefficients in the integral basis $1,w,\ldots,w^{p-2}$ are then $c_s-c_{p-1}$ for $s<p-1$.
\end{proof}

We can save a good deal of work by computing two moments of these counts before making the list itself. We write
\[
 \delta=\sum_i i\sigma(i),\;\; T=\sum_i\tau(i),\;\;
 A=\sum_i i^2\sigma(i),\;\; B=\sum_i i\sigma(i)^2,\;\;
 x=\sum_i i b_i,\;\; y=\sum_i\sigma(i)b_i
\]
in $\F_p$. The first test below removes permutations independently of the ordering of the diagonal.

\begin{proposition}\label{cubic}
Suppose $v(Tr(H))\ge2$ and $v(e_2)>2$. Then $\delta=T=0$. If moreover $v(e_2)\ge2m$, then
\[
 2(x-A)(y-B)+AB=0
\]
in the field $\F_p$.
\end{proposition}
\begin{proof}
We have $\sum b_i=\delta+T=0$. Also $v(e_2)>2$ forces the second moment $\sum_s s^2 c_s$ to vanish modulo $p$, by expansion in $\pi$ as in Lemma~\ref{split}. On expanding the squares we get
\[
 \sum_s s^2c_s=2\sum_i b_i\sum_j D_{ij}-\sum_{i<j}D_{ij}^2
             =2\delta\sum_i b_i-2\delta^2.
\]
Indeed $\sum_j D_{ij}=\delta$, and in the double sum of $D_{ij}^2$ only $4ij\sigma(i)\sigma(j)$ contributes, since the sums of first and second powers vanish. This gives $\delta=T=0$.

Under the stronger hypothesis Proposition~\ref{bins} shows that the third moment also vanishes, since $\sum_s s^3=0$. Its expansion gives
\[
 0=3\sum_{i<j}(b_i+b_j)^2D_{ij}
 -3\sum_{i<j}(b_i+b_j)D_{ij}^2+\sum_{i<j}D_{ij}^3.
\]
The first term is $-6xy$ by the row sum identity and $\sum b_i=0$. For the second we use
\[
 \sum_j D_{ij}^2=\sum_j j^2\sigma(j)^2-2iB-2\sigma(i)A,
\]
where the term $4i\sigma(i)\delta$ is zero. This gives $6Bx+6Ay$. Finally in the double sum of the cubes only the two products of the mixed sums $A,B$ survive. They have coefficient $-9$ each, giving $-9AB$ for the sum over $i<j$. Thus the third moment equals $-3(2(x-A)(y-B)+AB)$, as desired.
\end{proof}

For the remaining traces we need a test for divisibility by arbitrary powers of $\pi$. We use representatives $0,\ldots,p-1$ for exponents and write $v_p$ for the ordinary $p$-adic valuation on integers.

\begin{lemma}\label{height}
Given integers $c_0,\ldots,c_{p-1}$, set
\[
 q_\ell=\sum_{s=\ell}^{p-2}\binom{s}{\ell}(c_s-c_{p-1})
 \qquad(0\le\ell\le p-2).
\]
Then $v(\sum_s c_sw^s)$ is the minimum of $\ell+(p-1)v_p(q_\ell)$ over these $\ell$.
\end{lemma}
\begin{proof}
After eliminating $w^{p-1}$ and writing $w=1+\pi$, the sum becomes $\sum_\ell q_\ell\pi^\ell$. The nonzero terms have pairwise distinct valuations modulo $p-1$, so there is no cancellation at the minimum.
\end{proof}

To apply this observation to $t_k$, consider all closed walks $i_0,i_1,\ldots,i_k=i_0$ with a distinguished starting point, allowing repetitions. Give the edge $(i,j)$ the weight
\[
 b_j+(i-j)\sigma(j)=i\sigma(j)+\tau(j)
\]
in $\F_p$. If $c_s$ counts the walks of total weight $s$ then $t_k=\sum_s c_sw^s$ by matrix multiplication. Thus, after the first two tests, it suffices to apply Lemma~\ref{height} for $3\le k\le m$ with the respective thresholds $km$. This is both necessary and sufficient by Proposition~\ref{period} and $2e_2=t_1^2-t_2$.

\section{The enumeration at eleven}\label{sec:eleven}

There are $11!\,11^{10}$ normalized matrices at $11$. Even the trace test leaves $6\,234\,481$ possible diagonals per permutation. To avoid examining the same problem many times we first recall the changes of variables of \cite[Section 8]{newton}, keeping track of the diagonal type.

\begin{lemma}\label{orbit}
The numbers of normalized phases passing the successive trace and coefficient tests, for each diagonal type, are unchanged under precomposition and postcomposition of $\sigma$ by affine bijections, and under inversion of $\sigma$.
\end{lemma}
\begin{proof}
Reindex both rows and columns by $i\mapsto ai+b$, apply $w\mapsto w^c$, and conjugate by the diagonal with entries $w^{di}$, with $a,c$ nonzero. The new permutation and phase are
\[
 \sigma'(j)=ca\sigma(aj+b)+d,\quad
 \tau'(j)=c\tau(aj+b)+cb\sigma(aj+b)-dj
\]
up to subtraction of $\tau'(0)$. These transformations realize all the affine changes in question. They preserve the valuations, by uniqueness of the prime above $p$, and are bijective on phases modulo constants.

For inversion, transpose $H$ and reindex both sides by $\sigma^{-1}$. The exponent is now $i\sigma^{-1}(j)+\tau(\sigma^{-1}(i))$. By diagonal conjugation we can move the row phase to the columns and then normalize. In both operations the diagonal exponents are permuted, scaled by a nonzero constant and translated. This preserves the four types, allowing permutation of the two signs.
\end{proof}

For a permutation $s$ set $N(s)=(s-s(0))/(s(1)-s(0))$. Among the permutations fixing $0,1$ we therefore use the sets
\[
 \mathcal O_\sigma=
 \{N(s(a\,\cdot+b)):a\in\F_p^\times,\ b\in\F_p,\ s=\sigma,\sigma^{-1}\}.
\]
Repeated permutations in this set are counted once. These sets partition the normalized permutations, since inversion exchanges precomposition and postcomposition. The weight of a representative is $p(p-1)\#\mathcal O_\sigma$, with the first factor restoring the two prescribed values.

\begin{theorem}\label{eleven}
At $p=11$ there are exactly $15\,730$ normalized supersingular matrices. They consist of the $13\,310$ Clifford matrices together with the $2\,420$ examples of Theorem~\ref{transport} for $d=3,7$.
\end{theorem}
\begin{proof}[Proof by finite enumeration]
The implementation in \texttt{p11/newton3.cpp} proceeds as follows. Of the $9!$ permutations fixing $0,1$, precisely $33\,045$ satisfy $\delta=0$. This condition is invariant under the operations of Lemma~\ref{orbit}, as follows by changing the index in $\sum_i i\sigma(i)$. We obtain $173$ sets $\mathcal O_\sigma$.

For each representative take the distinct orderings in Theorem~\ref{patterns}. In type $1$ fix zero first. In types $2,3$ order each centered multiset and subtract its first entry. The unique center ensures that this produces no repetitions. Test the cubic condition of Proposition~\ref{cubic}, then compare the counts of Proposition~\ref{bins} modulo $11$, and finally apply the walk test in order of increasing length. The weighted numbers remaining are
\[
\begin{array}{crrrr}
\toprule
\text{Type}&v(e_2)\ge10&v(t_3)\ge15&v(t_4)\ge20&v(t_5)\ge25\\
\midrule
0&110&110&110&110\\
1&185\,126\,260&13\,200&1\,100&1\,100\\
2&18\,503\,320&33\,880&14\,520&14\,520\\
3&48\,400&0&0&0\\
\bottomrule
\end{array}
\]
All tests are integral. The largest walk count is at most $11^5$ and the largest binomial coefficient used is $\binom94=126$. Even $10\cdot126\cdot11^5$ fits in a signed $32$-bit integer. The weighted counts use signed $64$-bit integers, sufficient even before the cubic test since there are at most $11!\cdot6\,234\,481$ pairs after the diagonal test.

The last column sums to $15\,730$. Only two representatives contribute. The identity has weight $110$ and gives $121$ phases, exhausted by the quadratic phases. The other representative is
\[
 (0,1,2,8,10,6,4,9,7,3,5),
\]
of weight $2\,420$ with one phase per permutation. It is $1+(j-1)^7$, and $7$ is the inverse of $3$ modulo $10$. Thus both powers belong to this set. Theorem~\ref{transport} gives $2\,420$ distinct examples in it, which proves exhaustiveness.
\end{proof}

The order calculation in Section~\ref{sec:powers} gives $2\cdot11\cdot10=220$ examples of period $4$ and $2\cdot11\cdot10^2=2\,200$ of period $44$ outside the Clifford group. This proves the assertion at $11$ in Theorem~\ref{introcounts}.

As a check, the same computation at $5,7$ recovers the results of \cite[Section 8]{ct}. Here are the three enumerations together.
\begin{center}
\begin{tabular}{rrrrrr}
\toprule
$p$& Diagonals per $\sigma$ & Sets tested & Clifford & Exotic & Total\\
\midrule
$5$ & $125$ & $1$ & $500$ & $0$ & $500$\\
$7$ & $2\,401$ & $2$ & $2\,058$ & $3\,528$ & $5\,586$\\
$11$ & $6\,234\,481$ & $173$ & $13\,310$ & $2\,420$ & $15\,730$\\
\bottomrule
\end{tabular}
\end{center}
The first numerical column counts the diagonals passing the trace test. Both $\mathcal D_5$ and $\mathcal D_7$ are empty, whereas $\mathcal D_{11}=\{3,7\}$. Thus at $7$ the lower bound from power permutations misses precisely the $3\,528$ exotic examples.

The script \texttt{p11/newton3\_hist.py} checks the diagonal lists independently by running through all multisets and testing the power sums. It also checks the cubic identity on sampled orderings. The program \texttt{p11/periods.py} compares Proposition~\ref{countd} with direct enumeration of the exponents for all $93$ primes from $5$ through $499$.

There is also a short way of checking the periods of all $2\,420$ exotic matrices without raising them to the power $44$. With $q=-4ab^{d+1}$, the expected fourth power is $w^qI$ for $U$. Since $HH^*=11I$, we have
\[
 U^4=w^qI\quad\Longleftrightarrow\quad H^2=w^q(H^2)^*.
\]
Write $h_{ij}=i\sigma(j)+\tau(j)$ and form the array
\[
 n_{ij}(s)=\#\{k:h_{ik}+h_{kj}=s\}.
\]
The right hand side of the equivalence says exactly that $n_{ij}(s)=n_{ji}(q-s)$ for every $i,j,s$. Indeed the two lists have equal sum $11$, so their difference can represent zero at $w$ only if all its entries vanish. The same program checks these equalities and finds in each case at least one off-diagonal list with unequal entries. Thus $U^2$ is not scalar. This gives order $4$ modulo scalars, and the actual order follows from the value of $q$.

\section{Bordered moment matrices}\label{sec:border}

The diagonal lists become large very quickly. At $13$ the next step is to use the first terms of several characteristic coefficients at once, before choosing the phase. Denote by $s_1$ the smallest slope of the Newton polygon of $H$, as in Section~\ref{sec:problem}. In order to have $s_1\ge t$ we must have $v(e_k)\ge kt$ for every $k$. When $t$ is close to $m$ this forces many coefficients in the expansions of the $e_k$ to vanish. We will use the first one which can survive after the tests on $e_1,e_2$.

For $1\le R\le m-1$ define over $\F_p$
\[
 B_R=\left(\sum_i\sigma(i)^a i^b\right)_{1\le a,b\le R},
 \qquad X_R=\left(\sum_i i^b\tau(i)\right)_{1\le b\le R},
 \qquad Y_R=\left(\sum_i\sigma(i)^a\tau(i)\right)_{1\le a\le R},
\]
where $X_R,Y_R$ are columns. Put
\[
 C=\frac12\sum_i\tau(i)^2,\qquad
 Z_R=\begin{pmatrix} C & X_R^t\\ Y_R & B_R\end{pmatrix}.
\]
Thus $Z_1$ has bottom right entry $\delta$. In order to attain the second lower bound of \cite{newton} on $T=0$, the determinants that follow must be nonzero. Here every one of them must vanish. The residue formula is from \cite[Section 5]{newton}. We recall the argument to explain the extra row and column that enter the calculation at $13$.

\begin{lemma}\label{border}
Suppose $p\ge7$ and $T=\sum_i\tau(i)=0$ in $\F_p$. For $3\le k\le m$, set $r=k-1$, $h_k=k(k-1)/2$ and $c_r=\prod_{b=1}^r b!$. Then
\[
 v(e_k)\ge h_k+2,\qquad
 c_r\frac{e_k}{\pi^{h_k+2}}=\det Z_r\ (\pi),
\]
where the residue field is identified with $\F_p$.
\end{lemma}
\begin{proof}
Expand $w^{i\sigma(j)}$ by the binomial theorem in the index $i$. With indices from $0$ to $p-1$ set
\[
 L_{jb}=\binom jb,\qquad u_y=\frac{w^y-1}{\pi},\qquad
 \Delta_{aa}=\pi^a,\qquad
 W_{ab}=\sum_j u_{\sigma(j)}^a w^{\tau(j)}\binom jb,
\]
where $\Delta$ is diagonal and $u_y^0=1$ also for $y=0$. Since $L$ is unit triangular, the expansion gives $L^{-1}HL=\Delta W$. Taking principal minors yields
\[
 e_k=\sum_{\#S=k}\pi^{\sum_{s\in S}s}\det W_{S,S}.
\]

The entries $W_{0b},W_{b0}$ vanish modulo $\pi$ for $0\le b\le p-2$, by the sums of powers of field elements and $u_y=y\ (\pi)$. Also
\[
 W_{00}=\pi^2 C\ (\pi^3).
\]
Indeed the constant term is $p$, the linear coefficient is divisible by $p$ by hypothesis, and $\sum_j\binom{\tau(j)}2=C$ in $\F_p$. Here and in the binomial coefficients above, field elements are represented by integers between $0$ and $p-1$.

The smallest possible weight $\sum_{s\in S}s$ is $h_k$, attained only for $S=\{0,\ldots,r\}$. Every set of weight at most $h_k+2$ contains $0$, because omitting $0$ costs at least $k$. Its largest element is at most $k+1\le p-2$. In each such determinant we can therefore divide row $0$ and column $0$ by $\pi$. This proves the valuation bound and leaves only the least weight set to consider for the residue.

For $1\le a,b\le r$ we have modulo $\pi$
\[
 \frac{W_{0b}}{\pi}=\sum_j \tau(j)\binom jb,\qquad
 \frac{W_{a0}}{\pi}=\sum_j\sigma(j)^a\tau(j).
\]
For the second congruence, $u_y=y+\pi\binom y2\ (\pi^2)$ gives the extra sum $\frac a2\sum_j(\sigma(j)^{a+1}-\sigma(j)^a)$, which vanishes. The remaining block reduces to the mixed sums with $\binom jb$ in place of $j^b$. Changing the columns from binomials to powers multiplies the determinant by $c_r$, as required.
\end{proof}

For $k=2$ the set $\{1,2\}$ has weight $h_2+2$ and lacks $0$. This explains the need for the separate argument with the second coefficient. Combining the two calculations gives a convenient necessary condition for a large smallest slope.

\begin{proposition}\label{singular}
Suppose $p\ge7$, $2\le R\le m-1$, $t\ge2$ and $kt>h_k+2$ for $3\le k\le R+1$. If $s_1\ge t$, then $T=\delta=0$, and every leading principal square of $Z_R$ of size $3$ through $R+1$ is singular.
\end{proposition}
\begin{proof}
The first two inequalities $v(e_1)\ge t$ and $v(e_2)\ge2t$ give $T=\delta=0$ by Proposition~\ref{cubic}. For the other sizes apply Lemma~\ref{border} to $v(e_k)\ge kt$. The leading square of size $k$ is $Z_{k-1}$.
\end{proof}

\section{The enumeration at thirteen}\label{sec:thirteen}

At $13$ the method used at $11$ gives $676\,067\,041$ diagonals for each of $10\,026$ permutation representatives. We can do better by using the bordered determinants to find the phases directly. The point is that once we prescribe one side of the border, the determinants become equations in the coefficients of a polynomial, which we can solve in decreasing order of the degree.

We explain this first for any prime $p=2m+1\ge7$. Put $d=m-1$ and fix a permutation $\sigma$ with $\sigma(0)=0$ and $\delta=0$, as allowed by Lemma~\ref{orbit} and Proposition~\ref{cubic}. Write $x_i=i$, $y_i=\sigma(i)$ and $b=xy+\tau$, with products taken pointwise. We use the bilinear form
\[
 \langle f,g\rangle=\sum_i f_i g_i,
 \qquad \alpha_j=\langle x^j,\tau\rangle,\qquad
 \beta_j=\langle y^j,\tau\rangle.
\]
Thus $X_r,Y_r$ in the definition of $Z_r$ have entries $\alpha_j,\beta_j$ for $1\le j\le r$. Expanding along the border gives
\[
 J_r=\det Z_r=C\det B_r-X_r^t\,adj(B_r)Y_r.
\]
By Proposition~\ref{singular} we must have $J_r=0$ for $2\le r\le d$ in the finite order case. Indeed $(r+1)m>r(r+1)/2+2$ throughout this range.

\begin{proposition}\label{triangular}
Every normalized phase of sum zero is given uniquely by
\[
 \tau=\sum_{j=1}^d u_jx^j+zx^m-\sum_{j=1}^d\alpha_jx^{2m-j}
\]
with $u_j,z,\alpha_j\in\F_p$. For fixed $X_d$, the equation $J_d=0$ has degree at most $2$ in $z$ alone. Once $z$ is chosen, take $J_r=0$ for $2\le r<d$ in decreasing order, followed by the cubic test and $\sum_i b_i^2=0$. These equations are successively linear in $u_d,\ldots,u_1$, allowing zero coefficients.
\end{proposition}
\begin{proof}
Represent $\tau$ by its polynomial of degree at most $2m$. Its constant coefficient vanishes by normalization. Its coefficient at degree $2m$ vanishes because $\sum_i\tau(i)=0$. Indeed the sum of the $k$th powers over the field is $-1$ when $k$ is a positive multiple of $2m$, and zero otherwise. The same calculation gives the coefficient $-\alpha_j$ at degree $2m-j$ and
\[
 C=\frac12\langle\tau,\tau\rangle
   =\sum_{j=1}^d\alpha_j u_j-\frac{z^2}{2}.
\]
Each $Y_r$ is affine in $u_1,\ldots,u_d,z$. For $j\le r$ the coefficient of $u_j$ is column $j$ of $B_r$. Thus the coefficient of $u_j$ in $J_r$ is
\[
 \alpha_j\det B_r-X_r^t\,adj(B_r)B_r\,\xi_j=0,
\]
where $\xi_j$ is the $j$th basis vector. This cancellation holds even when $B_r$ is singular. It leaves only $z$ in $J_d$, then at most one new unknown at each step down to $J_2$.

Put $A=\langle x^2,y\rangle$ and $B=\langle x,y^2\rangle$. The cubic test reads $2\alpha_1\beta_1+AB=0$. Since $\langle x,y\rangle=0$, the coefficient of $u_1$ in $\beta_1$ vanishes, leaving a linear equation for $u_2$. Finally
\[
 \frac12\sum_i b_i^2=C+\langle xy,\tau\rangle+\frac12\langle xy,xy\rangle
\]
is linear in $u_1$, with coefficient $\alpha_1+A$.
\end{proof}

In fact, the first equation in this procedure has a special form. We make the projection argument of \cite[Sections 5--6]{newton} explicit in these coordinates. The reason is that the powers $x,\ldots,x^d$ are mutually orthogonal and each is orthogonal to itself. The same holds for the powers of $y$.

\begin{lemma}\label{topsquare}
Put $M=B_d$ and $q=(\langle y^j,x^m\rangle)_{1\le j\le d}$, viewed as a column. Let $\tau$ be a normalized phase of sum zero. If $M$ is invertible, then
\[
 J_d=-\frac{\det M}{2}\big(z+X_d^t M^{-1}q\big)^2.
\]
If $M$ has corank $1$, then $J_d$ is a nonzero multiple of $(v^t X_d)^2$ for a generator $v$ of $\ker M$. In higher corank $J_d$ vanishes identically.
\end{lemma}
\begin{proof}
Work in the space of functions vanishing at $0$ and having sum zero. Its basis $x,\ldots,x^{2m-1}$ has Gram matrix equal to minus the reversal matrix. Let $L_x,L_y$ be the spans of the first $d$ powers of $x,y$, respectively.

If $M$ is invertible, $L_x+L_y$ is a nondegenerate direct sum of dimension $2d$. Its orthogonal complement is generated by
\[
 h=x^m-\sum_{j=1}^d(M^{-1}q)_j x^j,\qquad \langle h,h\rangle=-1.
\]
Write $\tau=\sum_j a_j x^j+\sum_j c_j y^j+\lambda h$. We have $X_d=M^t c$, $Y_d=Ma$ and $\lambda=-\langle h,\tau\rangle=z+X_d^tM^{-1}q$. Thus $C=c^tMa-\lambda^2/2$, giving the formula.

If $M$ has corank $1$, let $u$ generate $\ker M^t$. The function $\sum_j u_j y^j$ belongs to $L_x^\perp=L_x+\F_p x^m$. Its square has sum zero, so its component along $x^m$ vanishes. It belongs to $L_x$ and is orthogonal to $L_y$, hence is a nonzero multiple of $\sum_j v_j x^j$. Scaling $u$ to make these functions equal gives $u^tY_d=v^tX_d$. Now $adj(M)$ is a nonzero multiple of $vu^t$ in corank $1$, and is zero in higher corank. This proves both assertions.
\end{proof}

We now return to $13$. Here $m=6$, and the $5$ moments in $X_5$ have $13^5=371\,293$ possible values. For most of the permutation representatives the lemma determines $z$ uniquely from these moments.

\begin{theorem}\label{thirteen}
For $p=13$ the normalized matrices of finite order are precisely the Clifford matrices. In particular $N_{13}=26\,364$.
\end{theorem}
\begin{proof}[Proof by finite enumeration]
Of the $11!$ permutations fixing $0,1$, precisely $3\,071\,563$ satisfy $\delta=0$. Keeping the least member of each $\mathcal O_\sigma$ gives $10\,026$ representatives of total weight $479\,163\,828$. The numbers with $B_5$ of corank $0,1,2,3,4,5$ are respectively
\[
 9\,000,\quad 995,\quad 25,\quad 5,\quad 0,\quad 1.
\]

For $10\,008$ representatives we use Proposition~\ref{triangular}. If $A=0$ and $B\ne0$, we first replace $\sigma$ by its inverse, by Lemma~\ref{orbit}. For each $X_5$ we try all $13$ values of $z$ in $J_5=0$. For each root we solve in turn for $u_5,u_4,u_3,u_2,u_1$. Whenever the coefficient of the unknown vanishes we keep all $13$ choices if the constant vanishes, and none otherwise. At this point $\sum_i b_i=\sum_i b_i^2=0$. We test the power sums of degrees $3,4,5$ to complete the first trace test, by Lemma~\ref{split}.

For the other $18$ representatives, including the identity, it is convenient to use the diagonal lists directly, since vanishing coefficients can make many choices possible at successive steps. We use Theorem~\ref{patterns} exactly as at $11$, followed by the cubic test. The programs \texttt{p13/triangular.cpp} and \texttt{p13/diagonals.cpp} specify the same list of $18$ indices in the lexicographic ordering, starting at $0$.

Both calculations finish with the bin test of Proposition~\ref{bins} and the walk counts of Lemma~\ref{height}. Here are the counts before restoring the permutation weights. The first two rows refer to different tests in the two columns.
\begin{center}
\begin{tabular}{lrr}
\toprule
Stage & Via moments & Via diagonals\\
\midrule
Successive equations or diagonal lists & $71\,303\,748\,932$ & $12\,169\,206\,738$\\
Remaining power sums or cubic test & $349\,671\,334$ & $1\,596\,581\,095$\\
$v(e_2)\ge12$ & $689$ & $3\,716$\\
$v(t_k)\ge6k$ for $3\le k\le6$ & $0$ & $169$\\
\bottomrule
\end{tabular}
\end{center}
All $169$ surviving phases occur at the identity, of weight $156$. Proposition~\ref{cliff} accounts for these by the phases of degree at most $2$. This gives $156\cdot169=26\,364$ as claimed.
\end{proof}

The file \texttt{p13/counts.txt} gives the counts for every representative. The largest walk count is at most $13^6$. In the expansion of a trace in powers of $\pi$, it suffices to retain the integer coefficients modulo $13^3$, since $v(13^3)=36$. The programs \texttt{p13/validate.cpp} and \texttt{p13/exact.cpp} check the equations on sample phases by direct determinant expansion and by the Newton identities, respectively.

Since $\Z_{12}^{\times}$ has exponent $2$, the set $\mathcal D_{13}$ is empty. This gives another case of equality in the bound of Section~\ref{sec:powers} and completes the proof of Theorem~\ref{introcounts}.

\section{Symmetries and power permutations at seventeen}\label{sec:seventeen}

At $17$ the group $\Z_{16}^{\times}$ is a $2$-group and $-1$ is not a square. Thus $\mathcal D_{17}$ is empty, by Proposition~\ref{countd}. The computation at $13$ suggests looking first at the permutations with $\delta=0$. There are now $141\,425\,168$ orbits of such permutations under the operations of Lemma~\ref{orbit}. Moreover, the number of moment vectors per orbit has gone up from $13^5$ to $17^7$. We can go considerably further if we ask which pairs have a symmetry.

For any prime $p\ge5$ draw the graph of $y=\sigma(x)$ in the affine plane, and attach to each point the value $b(x)=xy+\tau(x)$, up to adding a common constant. This records the normalized pair uniquely. Let
\[
 G=\big(Aff_1(\F_p)\times Aff_1(\F_p)\big)\rtimes\langle s\rangle,
 \qquad s(x,y)=(y,x),
\]
where $Aff_1(\F_p)$ is the group of affine bijections of the line. Under $(x,y)\mapsto(ax+c,dy+e)$ multiply the attached value by $ad$. Under $s$ keep it unchanged. The product $ad$ is unchanged on switching the axes, so this is a group action.

\begin{lemma}\label{decorated}
The action of $G$ on normalized pairs preserves finite order and the Clifford family.
\end{lemma}
\begin{proof}
The exponent in row $x$, column $z$ is $b(z)+(x-z)\sigma(z)$. An affine change of the coordinates multiplies this by $ad$ and adds $ae(x-z)$, up to a constant. These operations are Galois conjugation, diagonal similarity and multiplication by a root of unity. A Galois conjugation extended to $\sqrt p$ can introduce an extra sign, which does not affect finite order. For the switch let $K$ denote the new matrix before normalization. Then
\[
              K_{\sigma(x),\sigma(z)}=H_{zx}\,w^{\tau(z)-\tau(x)}.
\]
Thus we have transposition, simultaneous reindexing and diagonal similarity. For affine $\sigma$ the changes preserve the condition that $b$ have degree at most $2$, which is the Clifford condition in this case.
\end{proof}

A symmetry of the pair has to respect the attached values. A symmetry of the permutation graph alone can be lost when we choose the phases.

\begin{theorem}\label{seventeen}
At $p=17$ every exotic pair has trivial stabilizer in $G$. Consequently
\[
                   N_{17}=78\,608+147\,968q
\]
where $q$ is the number of exotic orbits.
\end{theorem}
\begin{proof}
Here $\#G=2(17\cdot16)^2=147\,968$. A nontrivial stabilizer has an element of order $17$ or $2$. An element of order $17$ acts by translations, giving $\sigma(x+c)=\sigma(x)+e$ with $c\ne0$. Iteration makes $\sigma$ affine, so Theorem~\ref{affine} applies.

An involution preserving the axes must reflect both, since a permutation graph cannot be fixed by moving just one coordinate. Translate the centers to zero. A switching involution has the form $(x,y)\mapsto(f(y),f^{-1}(x))$ and becomes $s$ after an affine change. In both cases the value multiplier is $1$, and a common additive change vanishes on applying the involution twice. We are left with the following possibilities.
\[
 \begin{array}{lll}
 \text{Reflection}&\sigma(-x)=-\sigma(x),& b(-x)=b(x),\\
 \text{Interchange}&\sigma^2=1,& b(\sigma(x))=b(x).
 \end{array}
\]
The two enumerations below show that each case gives only Clifford pairs. The orbit formula then follows by adding the $17^3\cdot16$ Clifford pairs.
\end{proof}

\subsection*{Reflection}

We give the details of the first enumeration. Write $x_i=i$, $y_i=\sigma(i)$ and $t=xy$, with pointwise products. The $8$ opposite pairs can be permuted and their signs chosen independently. This gives $2^8 8!=10\,321\,920$ odd permutations, of which $609\,552$ satisfy $\langle x,y\rangle=0$. Scaling the two axes and taking inverses leaves $2\,530$ representatives. An even $b$ with $b(0)=0$ allows exactly types $0$ and $2$ in Theorem~\ref{patterns}, since every nonzero value occurs an even number of times. There are $1+2\cdot8!=80\,641$ lists per representative.

Let $P$ implement $x\mapsto -x$. Since $b$ and $t$ are even, so is $\tau$. Hence $P$ commutes with $H$ and finite order of $H/\sqrt p$ implies finite order of $PH/\sqrt p$. The new permutation is $-\sigma$, with diagonal $b-2t$. This second diagonal is very effective in reducing the list. The tests on both matrices are invariant under the scalings and inversion just used. Indeed under inversion the functions $b,t$ are simply reindexed along the graph, and the products $(i-j)(y_i-y_j)$ are unchanged. The higher traces of $H$ are covered by Lemma~\ref{orbit}.

The program \texttt{p17/reflection.cpp} restores the permutation weights and gives the following counts for pairs centered at zero.
\begin{center}
\begin{tabular}{lr}
\toprule
Test imposed & Pairs remaining\\
\midrule
First trace of $H$ and $\delta=0$ & $49\,154\,882\,832$\\
First trace of $PH$ as well & $10\,672\,896$\\
Both second coefficients & $624$\\
Third trace of $H$ & $304$\\
Fourth through eighth traces of $H$ & $272$\\
\bottomrule
\end{tabular}
\end{center}
All $272$ pairs are accounted for by $\sigma(x)=ax$, $\tau(x)=ux^2$, with $a\ne0$. At $11$ the same test retains $20$ exotic pairs, given by $ax^3$ and $ax^7$ with zero phase.

\subsection*{Interchange}

The identity permutation is covered by Theorem~\ref{affine}. For each other involution choose a transposition and normalize it to $(0,1)$ by affine conjugation. Keep the least permutation among all such choices, including both orientations. The condition $\delta=0$ amounts to the sum of $(i-j)^2$ over transpositions being zero, by comparison with the identity. The program \texttt{p17/involutions.cpp} gives $46\,057$ representatives, covering $12\,487\,503$ nonidentity involutions with $\delta=0$.

For $f$ fixed points, type $2$ allows $f!!$ ways to select the singleton and pair the remaining fixed points. In type $3$ the $8$ single occurrences have to be fixed. Type $1$ is impossible. Including the constant case, the number of invariant lists per representative is therefore
\[
                   1+2\cdot8!\left(f!!+\binom f8\right).
\]
This gives $177\,451\,430\,377$ lists. We center each list at its exceptional value, since a common phase does not affect the tests.

The gain now comes from symmetry of the moment matrices. Since $\tau\circ\sigma=\tau$, we have $X_r=Y_r$, $B_r^t=B_r$ and $A=B$ in the notation of Section~\ref{sec:thirteen}. By the cubic test
\[
             2\alpha_1^2+A^2=0,\qquad
             \alpha_1=qA,\qquad q=5,-5\quad\text{in }\F_{17}.
\]
Take just one choice when $A=0$. Set $D=\langle t,t\rangle$. Since $\sum_i b_i^2=0$, we have $C=D/2-\langle t,b\rangle$. For $A\ne0$, expanding
\[
             J_2=-A^2 C-D\alpha_1^2+2A\alpha_1\alpha_2=0
\]
and using $q^2=-1/2$ gives the linear equation
\[
             \langle t+2qx^2,b\rangle=2q\langle x^2,t\rangle .
\]
Further linear equations follow from $J_r=0$ for $2\le r\le7$. If $B_r$ has corank $1$, its adjugate is a nonzero multiple of $vv^t$ for a kernel vector $v$. Thus $v^t X_r=0$. For $r\ge3$ with $B_{r-1}$ invertible, write $u$ for the first $r-1$ entries of the last column of $B_r$. Taking out the preceding block by a Schur complement and using $J_{r-1}=J_r=0$ gives
\[
                (\alpha_r-u^tB_{r-1}^{-1} X_{r-1})^2=0 .
\]
This again gives a linear equation. When both rules apply the equations agree.

The program \texttt{p17/swap.cpp} uses the resulting linear conditions for each grouping of the $8$ nonzero values. It orders the $8$ nonzero squares with the first fixed at $1$, then restores a common nonzero multiplier. This covers both square classes exactly once. An equation with nonzero right side determines the multiplier if it exists. For a homogeneous system all $16$ multipliers are tried when the ordering satisfies the equations. The zero list can pass the cubic test only for $A=0$ and is tested separately.

There remain $122\,391\,544$ candidates for the second coefficient test. Of these $23$ pass, then $19$ pass the third trace and $17$ the fourth. All $17$ survive through the eighth. In the chosen coordinates they have
\[
            \sigma(x)=1-x,\qquad b(x)=c(x-9)^2,\qquad c\in\F_{17},
\]
up to a constant. They are all Clifford. These counts are per representative, whereas the reflection table includes the weights. A pair can have both symmetries.

\subsection*{Power permutations with unrestricted phases}

The symmetry in Theorem~\ref{seventeen} involves both the graph and its
attached values. We can also use a symmetry of the graph alone, even when
the attached values break every symmetry of the pair.

\begin{theorem}\label{power17}
At $p=17$ suppose that
\[
  \sigma(x)=a(x+b)^d+c,\qquad a\in\F_{17}^\times,\quad b,c\in\F_{17},
   \quad 1\le d<16,\quad \gcd(d,16)=1.
\]
Then
$U$ has finite order exactly when $\sigma$ is affine and $\deg\tau\le2$.
This covers every graph admitting a symmetry of order $16$ in the
subgroup preserving the two axes separately.
\end{theorem}
\begin{proof}
The formula allows independent affine changes of the two coordinates. Interchanging them replaces $d$ by its inverse modulo $16$ and preserves the family. A symmetry in the stated subgroup intertwines two affine maps via $\sigma$.
If it has order $16$, the two maps are conjugate permutations of order
$16$. Translate their fixed points to zero. Their multipliers are then
$g,g^d$ with $g$ primitive and $d$ odd, giving
$\sigma(g^i)=g^{di}\sigma(1)$ and $\sigma(0)=0$.

By Lemma~\ref{orbit} we can take $\sigma(i)=i^d$. The affine case follows
from Theorem~\ref{affine}. For $d=15$ we have $\delta=-1$, so
Proposition~\ref{cubic} leaves $d=3,5,7,9,11,13$. For all six exponents
$A=B=0$ by oddness. Write
\[
 \alpha=\sum_i i\tau(i),\qquad \beta=\sum_i i^d\tau(i).
\]
We must have $\alpha\beta=0$. Switching axes exchanges $\alpha,\beta$
and replaces $d$ by its inverse modulo $16$. The six exponents are closed
under inversion, so it suffices to impose $\alpha=0$ for each of them.

Use the four lists from Theorem~\ref{patterns}, taking $b(0)=0$ in
type $1$ and centering the other types as in that theorem. A split
records $b(0)$ and the two multisets of values on $R_+$ and $R_-$.
For $a\ne0$ the substitution
\[
                  b'(ai)=a^{d+1} b(i)
\]
preserves finite order by Lemma~\ref{decorated}, and preserves
$\alpha=0$. On splits it scales the values and interchanges the two
multisets when $a$ is a nonsquare. Keep the least split in each orbit,
sorting residues in the order $0,\ldots,16$. For each split keep the
least ordering on $R_+$ under square multipliers stabilizing the split.
Try every ordering on $R_-$ whose contribution to $\alpha$ cancels that
of the first half. These reductions give a covering list, possibly with
repetitions up to symmetry.

We describe the three inexpensive coefficient tests used before forming
the signed counts. Work in $\F_{17}[Z]/(Z^7)$. The substitution
$w\mapsto\exp Z$ is well defined since the cyclotomic polynomial reduces
to $(X-1)^{16}$. Let $E_k$ be the image of $e_k$. By
Proposition~\ref{period} each $E_k$ with $1\le k\le8$ must vanish.
Writing $M_r=\sum_i i^r\exp(Z\tau(i))$, with $0^0=1$, gives
\[
 E_k=\sum_{\substack{S\subset\{0,\ldots,6\},\ |S|=k\\
                         \sum_{s\in S}s\le6}}
 \frac{Z^{\sum_{s\in S}s}}{\prod_{s\in S}s!}
 \det(M_{da+b})_{a,b\in S}.
\]
Indeed expand $\exp(Zij^d)$ into rank-one terms indexed by the power
of $Z$ and apply Cauchy--Binet to the sum of principal minors. All the
moments are additive over the two halves and the point $0$.

The program \texttt{power17/power17.cpp} first tests
$[Z^4]E_2=[Z^6]E_3=0$, then $[Z^5]E_2=0$. The file
\texttt{power17/formulas.py} verifies the expanded identities as polynomials over
$\F_{17}$. The last two columns count those passing Proposition~\ref{bins}
and those passing the remaining exact trace tests in Lemma~\ref{height}.
\begin{center}
\small
\begin{tabular}{rrrrrr}
\toprule
$d$ & Joined & First two & Third & $e_2$ & Finite\\
\midrule
3 & $87\,256\,736\,598$ & $586\,133\,100$ & $34\,486\,630$ & 7 & 0\\
5 & $87\,181\,883\,246$ & $318\,374\,530$ & $18\,727\,595$ & 5 & 0\\
7 & $88\,736\,786\,910$ & $288\,990\,357$ & $16\,997\,893$ & 3 & 0\\
9 & $87\,181\,883\,246$ & $568\,924\,074$ & $33\,524\,369$ & 15 & 0\\
11 & $87\,256\,736\,598$ & $586\,139\,464$ & $34\,492\,034$ & 5 & 0\\
13 & $87\,181\,883\,246$ & $585\,586\,922$ & $34\,446\,629$ & 6 & 0\\
\midrule
Total & $524\,795\,909\,844$ & $2\,934\,148\,447$ & $172\,675\,150$ & 41 & 0\\
\bottomrule
\end{tabular}
\end{center}
This excludes every nonaffine exponent for arbitrary phases.
\end{proof}

A general affine change of the plane can give a larger family. For instance, $(x,y)\mapsto(x,(y+3x)/4)$ takes the graph of $x^9$ to that of $(x^9+3x)/4$, which acts by $1$ on nonzero squares and by $9$ on nonsquares. In the formula of Theorem~\ref{power17}, the degree would force $d=9$ and the coefficient of $x^8$ would force $b=0$, contradicting the nonzero linear term.

\section{Quadratic phases and flags of mixed moments}\label{sec:flags}

The power family restricts the permutation and leaves the phase free. We now restrict the phase. The leading determinant for quadratic phases will also give the first equations for unrestricted pairs.

Let the permutation be arbitrary. Write $x_i=i$, $y_i=\sigma(i)$ and suppose
\begin{equation}\label{eq:quad}
 \tau(i)=A x_i^2+B y_i^2+L x_i+M y_i+C_0.
\end{equation}
The coefficients need not be unique. An affine change as in Lemma~\ref{decorated} replaces $A,B$ by $dA/a,aB/d$, and the switch interchanges them. In particular $AB$ is preserved for the transported representation. The common row and column sum condition concerns a different representative. Indeed, $H$ itself has just one nonzero column sum. Starting with the bistochastic kernel $w^{(i-y_j)^2}$, multiply the exponent by $-1/2$ by Galois conjugation and move the row phase $w^{-i^2/2}$ to the columns by diagonal similarity. This gives $A=B=-1/2$, the specialization used in \cite[Theorem~3.1]{second}.

For $1\le k\le m-1$ put $\Delta_k=\det B_k$ with $B_k$ as in Section~\ref{sec:border}, and set
\[
                 P_j(z)=\sum_{h=0}^j\binom{2h}{h}z^h.
\]
\begin{theorem}\label{quadcrit}
For every prime $p\ge5$ and every representation \eqref{eq:quad},
\[
 v(e_k)\ge\frac{k(k+1)}2,\qquad
 \frac{e_k}{\pi^{k(k+1)/2}}\equiv
 \frac{\Delta_k P_{\lfloor k/2\rfloor}(AB)}{\prod_{a=1}^k a!}\pmod\pi
 \qquad(1\le k\le m-1).
\]
In particular finite order forces every numerator on the right to vanish in $\F_p$.
\end{theorem}
\begin{proof}
By diagonal similarity move the terms in $x$ to the rows. This gives the kernel $w^{E(x_i,y_j)}$ with
\[
 E(X,Y)=AX^2+XY+BY^2+LX+MY+C_0.
\]
Use the representatives $0,\ldots,n$ with $n=p-1$. Put $V_{ia}=x_i^a$, $W_{ia}=y_i^a$ for $0\le a\le n$, with $0^0=1$. The Vandermonde determinants are units at $p$. Thus the matrix is $V Q W^t$ where $Q$ consists of the coefficients interpolating the kernel in each variable. Put $C=W^tV$, choose $\rho^2=\pi$ and let $D=\operatorname{diag}(\rho^a)$.

The matrix $G=D^{-1}QD^{-1}$ is integral locally. Indeed, for $0\le h\le n$ the coefficient of $\pi^h$ in the pointwise binomial expansion with reduced exponents is, modulo $p$, the interpolation of $\binom{E}{h}$. Reduction by $X^p-X,Y^p-Y$ cannot increase total degree. When $a+b>2h$ the corresponding interpolation coefficient is therefore divisible by $p$, gaining $n$ units of valuation. For $h=0$ the interpolation is exactly constant. It follows that the reduction $G_0$ of $G$ modulo $\rho$ is zero in odd total degree. In degree $a+b=2h$ its entry is the coefficient of $X^aY^b$ in $(AX^2+XY+BY^2)^h/h!$.

The matrix $V Q W^t$ is similar to $Q C$. Cauchy--Binet gives
\[
 e_k=\sum_{|I|=|J|=k}\rho^{\sum I+\sum J}
                      \det G_{I,J}\det C_{J,I}.
\]
Here $\sum I$ denotes the sum of the indices. Modulo $p$ the row and column of $C$ indexed by $0$ are supported at $n$. A minor divisible by $p$ gains $2n$ in the $\rho$-valuation, more than the maximal saving $2k$ from using $0$. If just one index set contains $0$ and the minor is a unit, the other must contain $n$, at a net cost at least $n-2k>0$ relative to using $1,\ldots,k$ twice. If both contain $0$, both must contain $n$, again at positive cost. Thus only $I=J=\{1,\ldots,k\}$ contributes at the indicated weight, with $C$-minor $\Delta_k$ modulo $p$.

On the larger square $0,\ldots,k$ the reduced coefficient matrix factors as
\[
 T_A\operatorname{diag}(1/a!)_{a=0}^k T_B^t,\qquad
 (T_A)_{ij}=[X^{i-j}]\exp(AX^2),
\]
where coefficients of negative degree are zero and the series are truncated. This follows by multiplying the three exponential series. The determinant is $1/\prod_{a=1}^k a!$. The inverse has entry $(0,0)$ equal to $\sum_{2j\le k}(2j)! (AB)^j/(j!)^2$, since $T_A^{-1}=T_{-A}$. The cofactor at $(0,0)$ is the desired $G_0$-minor. Finally $km>k(k+1)/2$ in this range, so Proposition~\ref{period} gives the last assertion.
\end{proof}

\begin{theorem}\label{quadratic17}
At $p=17$, for phases \eqref{eq:quad} the normalized matrix has finite order if and only if $\sigma$ is affine.
\end{theorem}
\begin{proof}[Proof by finite enumeration]
The affine assertion follows from Theorem~\ref{affine}. In $\F_{17}$ the roots of $P_1,P_2,P_3$ are respectively $\{8\},\varnothing,\{10\}$. Consequently
\[
 \Delta_1=\Delta_4=\Delta_5=0,\qquad
 (\Delta_2,\Delta_3)=(0,0)\quad\text{or}\quad(\Delta_6,\Delta_7)=(0,0).
\]
If the first pair is nonzero then $AB=8$, and if the second is nonzero then $AB=10$. These tests are invariant under the graph action. Indeed the changes in $B_k$ are triangular changes on both sides with nonzero diagonal, or transposition, as the sums of smaller pure powers vanish.

Normalize $\sigma(0)=0,\sigma(1)=1$. Choose the images of $2,\ldots,9$ in $\binom{15}8=6\,435$ ways and enumerate the $8!$ and $7!$ orderings on the two halves separately. Store partial moment matrices, putting the contribution of $1$ on the first side. Matching opposite first moments visits $76\,922\,108\,913$ permutations. Testing $\Delta_4,\Delta_5$ leaves $555\,954\,877$, and the disjunction leaves $21\,326\,365$. For $f=\sigma,\sigma^{-1}$ compare the resulting permutation with
\[
                 x\longmapsto\frac{f(ax+b)-f(b)}{f(a+b)-f(b)}
                   \quad(a\ne0).
\]
Taking the least list gives $39\,383$ representatives. The weight of each is $544$ divided by the number of these comparisons giving equality. An independent pass recomputes the minors by pivoting and checks that the weights sum to the preceding total.

The table counts normalized graphs before taking representatives, then representatives, then coefficient tuples on the nonaffine representatives. The first line includes the identity in the first two counts. We drop the scalar and take $C_0=0$.
\begin{center}
\small
\begin{tabular}{lrrrrrr}
\toprule
$AB$ & Graphs & Representatives & Tuples & $k=1$ & $k=2$ & $k=3$\\
\midrule
Unrestricted & $220\,423$ & $446$ & $37\,166\,845$ & $6\,056$ & $6$ & $0$\\
$8$ & $7\,381\,264$ & $13\,674$ & $63\,228\,576$ & $713$ & $0$ & $0$\\
$10$ & $13\,724\,678$ & $25\,263$ & $116\,816\,112$ & $730$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The first line means all seven minors vanish. For each allowed $(A,B)$ we test $L,M$ using $b_i=x_iy_i+\tau(i)$. The first moment vanishes automatically and the second is linear in $L,M$ because $\Delta_1=0$. We test $\sum b_i^j=0$ through $j=7$, then use the signed bins of Proposition~\ref{bins} and the exact walk counts of Lemma~\ref{height}. All six fail at length three. These six pairs reappear in the quartic search below. The programs are \texttt{quad17/separable.cu} and \texttt{quad17/finish.cpp}.
\end{proof}

\subsection*{The unrestricted permutation count}

We justify the count of $141\,425\,168$ permutation orbits used at the beginning of Section~\ref{sec:seventeen}. The program \texttt{p17/orbits.cpp} uses Burnside's lemma on the permutations with $\delta=0$, before choosing $b$. For a subset $S$ of possible images, count bijections from $0,\ldots,\#S-1$ onto $S$ according to their mixed moment. Assigning the last position to $j\in S$ adds $(\#S-1)j$ to the moment for $S-\{j\}$. For involutions on $S$, the least element $i$ is fixed or paired with $j$, contributing $i^2$ or $2ij$. Start with the empty bijection of moment zero. At $17$ these recursions give respectively $20\,922\,813\,624\,336$ permutations and $12\,487\,504$ involutions, including the identity.

A fixed graph for an element preserving the axes intertwines two affine maps. Besides the identity pair we can have two nonzero translations, giving $17$ choices of graph per pair, or two maps of the same order $d>1$ with fixed points. Translate their centers to zero. There are $n=16/d$ cycles of length $d$ on each side, giving $d^n n!$ choices. The mixed moment vanishes automatically unless the slopes are inverse, since their product multiplies the moment. For inverse slopes, matching the cycle starting at $i$ to the one starting at $j$ contributes $dij$. The same subset recursion over cycles, allowing every offset, counts the zero moments.

For a switch $(x,y)\mapsto(f(y),g(x))$ the equation is $(f\circ\sigma)^2=f\circ g$. There are $17\cdot16$ choices of $f$ for each product. The identity product gives the involutions above. A nonzero translation has a unique square root, since its centralizer consists of translations. Otherwise the product has a fixed point and cycles of even length $d>1$. A root must pair those cycles, with $d$ offsets per pair. The mixed moment vanishes automatically since the switch multiplies it by the slope of $f\circ g$, which differs from $1$.

The sums of the fixed graph counts over elements preserving and interchanging the axes are $20\,922\,994\,292\,992$ and $3\,404\,965\,632$. Dividing their sum by $147\,968$ gives $141\,425\,168$ orbits. This count indicates the size of the remaining problem.

\subsection*{The regular case for unrestricted phases}

The preceding computation settles one subspace of phases on every graph. The bordered determinants give a different description of the remaining search when the moment matrices have full rank from size two on. It applies in all characteristics $p\ge7$.

\begin{proposition}\label{flag}
Set $d=m-1$, assume $\sigma(0)=0$, $\Delta_1=0$, and suppose $\Delta_j\ne0$ for $2\le j\le d$. The number of phases with $\tau(0)=\sum\tau=0$ satisfying
\[
 J_2=\cdots=J_d=0,\qquad 2\alpha_1\beta_1+AB=0,\qquad \sum_i b_i^2=0
\]
is exactly $p(p-1)(2p-1)^{d-2}$. Here $A=\langle x^2,y\rangle$, $B=\langle x,y^2\rangle$ as in Section~\ref{sec:thirteen}. In suitable triangular bases, at each degree from $3$ to $d$ at most one of the two coordinates can occur.
\end{proposition}
\begin{proof}
Keep $X_1=x,X_2=x^2,Y_1=y,Y_2=y^2$, using local notation for functions. For $j\ge3$ subtract from $x^j$ a unique combination of smaller positive powers to obtain $X_j$ orthogonal to $y,\ldots,y^{j-1}$. Define $Y_j$ symmetrically. The cross pairing is now block diagonal with first block $B_2$ and successive scalars $h_j=\Delta_j/\Delta_{j-1}$. By Lemma~\ref{topsquare}, $J_d=0$ is equivalent to
\[
                       \tau=\sum_{j=1}^d(u_jX_j+v_jY_j)
\]
with unique coefficients. Since all pairings on the same side vanish, the Schur complement gives $J_r/\Delta_r=\sum_{j>r}h_j u_jv_j$ for $2\le r\le d$. Taking differences gives $u_jv_j=0$ for each $j\ge3$, with $2p-1$ choices independently.

Now $\alpha_1=Bv_2$, $\beta_1=Au_2$ and $AB=-\Delta_2\ne0$, so $u_2v_2=-1/2$ gives $p-1$ choices. The last equation divided by two is affine in $u_1,v_1$ with coefficients $A+Bv_2$ and $B+Au_2$. Their simultaneous vanishing would give $u_2v_2=1$, impossible here. This gives exactly $p$ completions.
\end{proof}

\subsection*{Singular blocks and simultaneous flags}

There is a uniform description of the equations of Proposition~\ref{flag} even when some or all of the intermediate blocks are singular. Use $d=m-1$, $\sigma(0)=0$, $\Delta_1=0$ and the space of normalized phases of sum zero from Lemma~\ref{topsquare}. We use the term flag for a nested sequence of subspaces. Write $L_r^x,L_r^y$ for the spans of the first $r$ positive powers of $x,y$ respectively.

\begin{theorem}\label{signedflags}
There is a basis $e_1,\ldots,e_d,z,f_d,\ldots,f_1$ with the only nonzero pairings
$\langle e_i,f_i\rangle=1$ and $\langle z,z\rangle=2\kappa\ne0$, apart from symmetry. The $x$-flag is given by the first $r$ vectors $e_i$. The $y$-flag is given by the first $r$ terms of an ordering of one vector from each pair $e_i,f_i$. For
\[
 \tau=\sum_i(u_i e_i+v_i f_i)+t z,
 \qquad C=\sum_i u_iv_i+\kappa t^2,
\]
the equation $J_r=0$ has the following description.
\begin{enumerate}
\item If $B_r$ is invertible, it reads $\sum_{i>r}u_iv_i+\kappa t^2=0$.
\item If $B_r$ has corank one, there is a unique unmatched $e_a$ in the $x$-list and a unique unmatched $q$ in the $y$-list. The equation is $v_a\langle q,\tau\rangle=0$, a product of two coordinates, possibly repeated.
\item In higher corank it is automatic.
\end{enumerate}
This description holds simultaneously at all levels.
\end{theorem}
\begin{proof}
Extend both power flags through degree $N=2d+1$ in the phase space. They are self-dual since their Gram matrices are minus reversal. Express successive $y$-powers in the $x$-basis and eliminate previously used pivots, always taking the largest remaining degree as pivot. The resulting columns in order of increasing pivot give a basis $w_i$ adapted to both flags. Write $a_i$ for the position of $w_i$ in the second flag.

The numbers $\dim(L_i^x\cap L_j^y)$ count pairs $(k,a_k)$ with $k\le i$, $a_k\le j$. Self-duality gives
\[
 \dim(L_i^x\cap L_j^y)=i+j-N+\dim(L_{N-i}^x\cap L_{N-j}^y).
\]
Taking first differences in both indices yields $a_{N+1-i}=N+1-a_i$. Pairings vanish when either pair of positions sums to at most $N$. The opposite pairings are nonzero by nonsingularity.

Starting at the outside, scale the opposite partner $v$ of $e=w_i$ so that $\langle e,v\rangle=1$, then replace it by $v-\langle v,v\rangle e/2$. Subtract $\langle w_k,v\rangle e$ from every intermediate vector $w_k$. These operations preserve both flags because a nonzero correction requires $a_k>a_i$ by the preceding vanishing rule. Repeat inside the orthogonal complement. The resulting basis has the asserted form. The first $d$ vectors of the second flag contain neither the center nor both members of a pair, by self-duality.

With these adapted bases the lower right block of $Z_r$ has a single $1$ for every matched pair and zero elsewhere. These basis changes multiply the bordered determinant by a nonzero scalar. Eliminating the matched pairs gives the stated tail sum, the two unmatched entries or an identically singular border, respectively.
\end{proof}

For clarity we give the counting procedure for the simultaneous system
\[
  J_r=0\ (2\le r\le d),\qquad 2\alpha_1\beta_1+AB=0,\qquad
  C+\langle xy,\tau\rangle+\langle xy,xy\rangle/2=0.
\]
If $\Delta_2\ne0$, the first two pairs can be treated separately as in Proposition~\ref{flag}. Their contribution is $p(p-1)$ for every admissible choice of the remaining coordinates. Indeed the complement is orthogonal to $x,x^2,y,y^2$, the cubic test fixes the product of the two quadratic coefficients, and the last equation gives one nontrivial affine constraint on the two linear coefficients.

For each pair at indices $3,\ldots,d$ record which coordinates are nonzero, with four possibilities. Discard patterns violating a corank-one equation. Make cuts after every index $r\ge2$ with $\Delta_r\ne0$, including $2$. Between consecutive cuts the products $u_i v_i$ must sum to zero. If exactly $a$ products in this interval are nonzero, their possible values have count
\[
                 \frac{(p-1)^a+(p-1)(-1)^a}{p}
\]
by additive character orthogonality. After the last cut the products must sum to $-\kappa t^2$. Summing over $t$ gives $(p-1)^a$ possibilities including $t$, since all nonzero target sums have the same count. Multiply these factors and one factor $p-1$ for every pair having at least one nonzero coordinate, then sum over the retained patterns. This works for all coranks, and a final cut at $d$ forces $t=0$.

If $\Delta_2=0$ then $AB=0$ and the cubic equation is $J_1=0$. For each product constraint use
$\mathbf1_{uv=0}=\mathbf1_{u=0}+\mathbf1_{v=0}-\mathbf1_{u=v=0}$.
For every resulting restriction to a coordinate subspace, partition at the same cuts, now starting at zero. The block before the first cut is free, the subsequent blocks have quadratic sum zero, and the final block includes the central variable. With no cuts there is just one free block including the center. Record in each block the joint distribution of its contributions to $C$ and $\langle xy,\tau\rangle$ by convolving the tables for individual pairs over $\F_p^2$. Retain quadratic sum zero where required, and convolve the distributions of the sums of the two contributions to impose the last equation. This computes the exact number with no enumeration of individual phases.

The program \texttt{flags/check.py} recovers independently the first count of each of the $10\,008$ triangular orbits at $13$, totaling $71\,303\,748\,932$. On the other $18$ orbits the same moment equations give $96\,106\,936\,731$ candidates before testing any higher power sums. These latter counts are for a different test from the direct diagonal lists of Section~\ref{sec:thirteen}. At $17$ the support calculation for $\Delta_2\ne0$ requires at most $4^5$ patterns per graph. This parametrizes the initial equations, leaving the higher residual conditions to impose.

\section{Interior eigenvalues and higher residues}\label{sec:residues}

The flags give equations for the first nonzero terms of the characteristic coefficients. To find further equations we follow one eigenvalue at a time. The symmetry of the spectrum puts a second constraint on each lift.

The first moment tests only use one residue of each coefficient. A simple eigenvalue of a smaller matrix gives a way to access several more residues simultaneously. Throughout this argument put $n=p-1=2m$, assume $\sigma(0)=0$, and write $x=i,y=\sigma(i)$. Use the Teichm\"uller lifts $\widehat x,\widehat y$ to the ring $\Z_p$ of $p$-adic integers (the unique lifts satisfying $T^p=T$). We use $0^0=1$ and extend the notation $\Delta_j=\det B_j$ to $j=m$ by the same moment formula. For $1\le a\le n$ put
\[
 g_a=\frac1n\sum_{t\ne0}\widehat t^{-a}(w^t-1),\qquad g_0=1,
 \qquad M_{ab}=\sum_i\widehat y^a\widehat x^b w^{\tau(i)}\quad(0\le a,b\le n).
\]
The interpolation formula on $\F_p^\times$ gives
$w^{xy}=\sum_{a=0}^n g_a\widehat x^a\widehat y^a$ also at zero, and
$g_a/\pi^a\equiv1/a!\pmod\pi$. Indeed, for $1\le h<a$ the coefficient of $\pi^h$ in the defining sum is divisible by $p$ by summing $t^{-a}\binom th$ in the field. At $h=a$ only the leading monomial contributes.

\begin{theorem}\label{interior}
Assume $3\le j\le m$ and $\Delta_{j-1}\Delta_j\ne0$. Let $D=\operatorname{diag}(g_1,\ldots,g_n)$ and $M^+$ be the submatrix on $1,\ldots,n$. Then $DM^+$ has a unique simple eigenvalue $\lambda$ of valuation $j$. Let $f,g'$ be right eigenvectors of $DM^+$ and $D(M^+)^t$ respectively at $\lambda$, normalized by $f_j=g'_j=1$. Put
\[
 F(\widehat x)=\sum_{a=1}^n f_a\widehat x^a,\qquad
 G(\widehat y)=\sum_{a=1}^n g'_a\widehat y^a,
\]
where $g'_a$ denotes coordinate $a$ of the second eigenvector. If $U$ has finite order, then
\[
 v\!\left(\sum_i w^{\tau(i)} F(\widehat x)\right)
 +v\!\left(\sum_i w^{\tau(i)} G(\widehat y)\right)
 \ \ge\ \frac{j(j+1)}2,
\]
with equality when $j<m$.
\end{theorem}
\begin{proof}
Write $P(T)=\det(TI-DM^+)$ and $T_k=k(k+1)/2$. The coefficient at $T^{n-k}$ has valuation at least $T_k$, with equality for $k=j-1,j$ by the unique least-weight principal minor. Hence $P(\pi^j Z)/\pi^{T_j+(n-j)j}$ reduces to $Z^{n-j}$ times a linear polynomial with both coefficients nonzero. Hensel's lemma gives the asserted root, with
\[
 v(P'(\lambda))=T_j+(n-j)j-j.
\]
In the right eigenvector equations multiply row $a$ by $1/g_a$ for $a<j$ and by $1/\lambda$ for $a>j$. On deleting row and column $j$ the reduction is block upper triangular with invertible blocks $B_{j-1}$ and $-I$. Thus the normalized eigenvector exists and is integral, with $v(f_a)\ge a-j$ for $a>j$ by the original equation. The same holds for the second vector, since $D(M^+)^t$ is similar to $(DM^+)^t$.

Writing $g'$ for this second vector, $\ell^t=(g')^tD^{-1}$ is a left eigenvector. The $j$th term alone gives the minimum in $\ell^tf$, so $v(\ell^t f)=-j$. The full matrix $H$ is similar to $\operatorname{diag}(1,D)M$ by the Vandermonde matrix of the lifts. Expanding its characteristic polynomial at $\lambda$ along the border and using
$\operatorname{adj}(\lambda I-DM^+)=P'(\lambda)f\ell^t/(\ell^t f)$
gives
\[
 \det(\lambda I-H)=-\frac{P'(\lambda)}{\ell^t f}
     \left(\sum_i w^{\tau(i)}F(\widehat x)\right)
     \left(\sum_i w^{\tau(i)}G(\widehat y)\right).
\]
For finite order the left hand side has valuation at least $pj$, with equality for $j<m$. Subtraction gives $pj-T_j-(n-j)j=j(j+1)/2$.
\end{proof}

\begin{corollary}\label{degreeinterior}
Under the hypotheses of Theorem~\ref{interior} suppose $\tau=u(x)+v_0(y)$ with $D_1=\deg u\ge2$, $D_2=\deg v_0\ge2$. Form the two numbers
\[
 q_1=\min\{(n-j)/D_1,\ j/D_2\},\qquad
 q_2=\min\{(n-j)/D_2,\ j/D_1\}.
\]
If both minima are integers and each minimum is strict, $U$ has infinite order.
\end{corollary}
\begin{proof}
In the first sum of Theorem~\ref{interior} use the identity
\[
 \sum_i w^{\tau(i)}F(\widehat x)
 =\sum_i w^{u(x)}F(\widehat x)
 +\sum_i (1-w^{-v_0(y)}) w^{\tau(i)}F(\widehat x).
\]
The first term has valuation at least $(n-j)/D_1$, with equality when this bound is integral. Indeed expand in $\pi$ using representatives of $u(x)$ between $0$ and $n$. At order $h$ and degree $a$ of $F$, a term with $hD_1+a<n$ gains $n$ in valuation from the pure power sum. The other terms cost at least $h+\max(0,a-j)$, reaching the bound only for $a=j$, $hD_1=n-j$, with nonzero residue $-\operatorname{lc}(u)^h/h!$.

For the second term the eigenvector equation gives
\[
 \sum_i\widehat y^b w^{\tau(i)}F(\widehat x)
       =\lambda f_b/g_b\qquad (1\le b\le n).
\]
Thus the sum on the left has valuation at least $\max(0,j-b)$ and is a unit for $b=j$. Absorb the constant of $v_0$ into $u$ so $v_0(0)=0$. Expand $1-w^{-v_0(y)}$ using the reduced exponent for $-v_0(y)$. Its coefficient at order $h\ge1$ is modulo $p$ a polynomial of degree at most $hD_2$ with zero constant term. At orders up to $j/D_2$ this suffices, since the discarded multiples of $p$ gain $n$. The cost is at least $h+\max(0,j-hD_2)$, reaching $j/D_2$ only when $hD_2=j$, with nonzero leading coefficient. This proves valuation $q_1$ for the full sum when its minimum is integral and strict. Interchanging coordinates gives $q_2$. But $q_1+q_2\le j<j(j+1)/2$, contradicting Theorem~\ref{interior}.
\end{proof}

In particular if $D_1>D_2$ and $D_1\mid m$, the choice $j=m$ works whenever $\Delta_{m-1}\ne0$. Indeed $\Delta_m\ne0$ then follows from complementary minors. On indices $1,\ldots,n-1$ the full mixed matrix is a change of basis times minus the reversal matrix, since the two power bases have Gram matrix minus reversal as in Lemma~\ref{topsquare}. Its inverse is its transpose conjugated by reversal, so the minors of sizes $m-1$ and $m$ vanish together. Another choice is $j=\operatorname{lcm}(D_1,D_2)\ge3$ whenever $j(1+\max(D_1/D_2,D_2/D_1))<n$ and the two indicated minors are nonzero.

\begin{corollary}\label{quartic17}
At $17$, if $\Delta_1=0$ and $\Delta_2,\ldots,\Delta_7$ are nonzero, every phase of the form $u(x)+v_0(y)$ with both degrees at most four gives infinite order.
\end{corollary}
\begin{proof}
The two degrees must be at least two by the cubic equation, since a side of degree at most one gives $\alpha_1=0$ or $\beta_1=0$ by the pure power sums and $\Delta_1=0$. Up to switching the axes, the choices of $j$ in Corollary~\ref{degreeinterior} are
\[
\begin{array}{c|rrrrrr}
(D_1,D_2)&(2,2)&(3,2)&(3,3)&(4,2)&(4,3)&(4,4)\\ \hline
 j&4&6&3&4&8&4 .
\end{array}
\]
In particular a putative solution under Proposition~\ref{flag} must use some degree from five to seven.
\end{proof}

For a quantitative version, suppose that the hypotheses of Proposition~\ref{flag} hold and $3\le j<m$. Modulo $\pi$, $F$ is the monic polynomial $X_j$ of Proposition~\ref{flag}, since the equations at indices below $j$ impose orthogonality to $y,\ldots,y^{j-1}$. The analogous reduction of $G$ is $Y_j$. Both zeroth-order sums of these eigenvectors vanish modulo $\pi^2$ even before multiplication by the phase. Indeed the sums of Teichm\"uller powers vanish exactly except at degree $n$, whose coefficient has valuation at least $n-j$. Thus the first residues after division by $\pi$ are $(\Delta_j/\Delta_{j-1})v_j$ and $(\Delta_j/\Delta_{j-1})u_j$, respectively. If one coordinate is nonzero, the opposite sum must have valuation exactly $j(j+1)/2-1$. In degrees $5,6,7$ at $17$ these required valuations are $14,20,27$. The script \texttt{flags/interior.py} checks the leading orders in the six degree cases directly on sample graphs by truncated eigenvector expansions.

\subsection*{The second residue on regular graphs}

A second residue of the same eigenvectors cuts down the phase count even when the degree test has a nonintegral minimum. In the bases of Proposition~\ref{flag} write
\[
 u(x)=\sum_{i=1}^d u_iX_i(x),\quad v_0(y)=\sum_{i=1}^d v_iY_i(y),\quad
 U_i=[x^i]u,\quad V_i=[y^i]v_0,\quad h_j=\Delta_j/\Delta_{j-1}.
\]
Thus $U_i-u_i$ depends only on higher $u$-coordinates, and similarly for $V_i$.

\begin{proposition}\label{nextres}
Under Proposition~\ref{flag}, suppose $3\le j\le d$, $u_j\ne0$ and $\deg v_0<j$. If $U$ has finite order, then
\[
 \langle X_j,u^2-v_0^2\rangle+
 \frac{2h_j}{j}\,[x^{j-1}]X_j\,V_{j-1}=0.
\]
For $d=m-1\ge5$, on each regular graph there are at most $5p(p-1)(2p-1)^{d-3}$ normalized phases giving finite order.
\end{proposition}
\begin{proof}
Let $F$ be as in Theorem~\ref{interior}. Since $u_j\ne0$, the sum involving $G$ has valuation one, so the sum involving $F$ vanishes modulo $\pi^3$. Split this last sum as in Corollary~\ref{degreeinterior}. In the pure term $\sum_i w^{u(x)}F(\widehat x)$ the residue at order two is $\langle X_j,u^2\rangle/2$. Indeed $F$ has degree at most $j+1$ modulo $\pi^2$, $(j+1)+d<n$, and $\sum_i F(\widehat x)$ has valuation at least $n-j$. Thus the constant and linear terms in the expansion of $w^u$ contribute nothing through order two.

In the second term expand $1-w^{-v_0}=\pi v_0-\pi^2(v_0^2+v_0)/2$ modulo $\pi^3$, using any integral lifts of the exponents. The term in $\pi^2$ contributes $-\langle X_j,v_0^2\rangle/2$ by orthogonality. For the linear term the eigenvector equation yields
\[
 \pi\sum_i v_0(y) w^{\tau(i)}F(\widehat x)
      \equiv\pi\sum_{a=1}^{j-1} V_a\lambda f_a/g_a\pmod{\pi^3}.
\]
Only $a=j-1$ contributes, and $\lambda/g_j\equiv h_j$ by the $j$th row, while $g_j/(\pi g_{j-1})\equiv 1/j$. This proves the identity.

For the count put $P=2p-1$. If $u_d=v_d=0$, Proposition~\ref{flag} leaves $p(p-1)P^{d-3}$ choices. Otherwise switch sides so that $u_d\ne0$. Fix the coordinates in degrees three and above and use the identity at $j=d$. The term $\langle X_d,u^2\rangle$ equals $-[x^n]X_du^2$ since $3d<2n$. Its dependence on $u_2$ is linear with coefficient $-2u_d$ and it is independent of $u_1$. If $\deg v_0\le d-2$, the term in $v_1$ vanishes by orthogonality and the dependence on $v_2$ is at most linear. Indeed the square of the quadratic term has degree $4<d$. Together with $u_2v_2=-1/2$ this gives at most two pairs, then at most $2p$ completions. For $\deg v_0\le d-3$ there is only one possible pair.

If $\deg v_0=d-1$, the coefficient of $v_1$ is $-2h_dv_{d-1}\ne0$, so each quadratic pair fixes $v_1$. The diagonal second moment then fixes $u_1$ unless $A+Bv_2=0$ in the notation of Proposition~\ref{flag}. There is at most one exceptional pair, giving at most $(p-2)+p=2p-2$ completions in total. The two top orientations with $p-1$ leading coefficients each now give the claimed bound.
\end{proof}

\begin{corollary}\label{regularcount}
At $17$ the $10\,644\,826\,896$ choices per regular graph of Proposition~\ref{flag} reduce to at most $1\,110\,596\,128$ possible finite order phases.
\end{corollary}
\begin{proof}
Set $p=17$, $P=33$, $a=p-1$, $b=2p-2$. Corollary~\ref{quartic17} leaves top degree $j=5,6,7$. Fix its side to be $x$ and its coefficient to be a specified nonzero value. The bounds before restoring the factor $2a$ are
\[
\begin{array}{c|l|r}
 j&\text{bound per side and leading coefficient}&\text{after multiplying by }2a\\ \midrule
7&aP^3b+paP^2(2p)+p^2P^2p &1\,082\,274\,336\\
6&aP^2b+paPp+pPpa &27\,608\,064\\
5&aPb+pap+ab+pa &713\,728
\end{array}
\]
For $j=7$ the three terms correspond to opposite degrees $6,5,\le4$ as in the preceding proof. For $j=6$, degree $5$ opposite again fixes $v_1$. If $v_5=0$ and $v_4\ne0$, the coefficient of $v_2$ is $-2h_6v_4$ while $u_2$ does not occur, giving one quadratic pair. If $v_5=v_4=0$, the coefficient of $u_4$ is $-2u_6$ and we solve for $u_4$, leaving at most $pa$ low completions. In this case $v_0^2$ pairs with $X_6$ only through its leading degree six term.

For $j=5$ the term $\langle X_5,u^2\rangle$ vanishes by degree. Opposite degree four fixes $v_1$ and degree three fixes $v_2$. At opposite degree two we must have $u_4=0$, since otherwise the identity at index four would give $h_4v_2^2=0$. If $u_3\ne0$ the identity at index three then fixes $v_1$, and if $u_3=0$ we keep all $pa$ completions. These are the last two terms. Summation proves the bound.
\end{proof}

\subsection*{The middle eigenvalue and simultaneous higher residues}

Denote the sums of Theorem~\ref{interior} by $S_F,S_G$ and use a bar for the local automorphism $w\mapsto w^{-1}$.

\begin{theorem}\label{middlebound}
Suppose $\sigma(0)=0$, $m\ge3$ and $\Delta_{m-1}\ne0$. For the eigenvalue at $j=m$,
\[
  2v(S_F)=2v(S_G)=v(\lambda\bar\lambda/p-1).
\]
Thus finite order requires both sums to vanish modulo $\pi^{\lceil m(m+1)/4\rceil}$, even if some earlier minors vanish. At $17$ each valuation must be at least $18$.
\end{theorem}
\begin{proof}
The complementary minor argument after Corollary~\ref{degreeinterior} gives $\Delta_m\ne0$. On nonzero indices let $R_{ij}=(w^{i\sigma(j)}-1)w^{\tau(j)}$ and $s_j=w^{-\tau(j)}$. The vector $f_*=(F(\widehat i))_{i\ne0}$ satisfies $Rf_*=\lambda f_*$ by interpolation. Summing the geometric series gives $R^*R=p(I+ss^*)$, hence
\[
             (\lambda\bar\lambda/p-1) f_*^*f_*=S_F\overline{S_F}.
\]
The reduction of $F$ is monic of degree $m$ with zero constant term, so $f_*^*f_*\equiv-1$ by the pure power sums. Interchange $x,y$ in the kernel, replacing $i\sigma(j)$ by $\sigma(i)j$. The same argument applies to $G$ at the same eigenvalue. Now use Theorem~\ref{interior}.
\end{proof}

All higher residues can be computed recursively. Write $\lambda=\pi^j L$ and $f_a=\pi^{(a-j)_+}b_a$, $b_j=1$, where $r_+=\max(r,0)$. The rows to solve are
\[
 (g_a/\pi^a)\sum_c M_{ac}\pi^{(c-j)_+} b_c
                  -\pi^{(j-a)_+}L b_a=0\qquad(1\le a\le n).
\]
Modulo $\pi$, rows of index less than $j$ determine $b_1,\ldots,b_{j-1}$ by $B_{j-1}$ with unit row factors. Row $j$ determines $L\equiv h_j/j!$, and remaining rows give $b_a$ by division by $L$. The same triangular Jacobian determines each successive digit by applying its inverse to the negative residual divided by the current power of $\pi$. The procedure takes place in the cyclotomic valuation ring, so the carry at order $p-1$ is retained.

Return to the regular hypotheses of Proposition~\ref{flag} and suppose $d=m-1\ge5$. Extend $X_i,Y_i$ through $m+1$ by the same triangular construction, and put $c_i=[x^{i-1}]X_i$, $d_i=[y^{i-1}]Y_i$. Write $v_{<j},v_{>j}$ for partial sums of $v_0$ in the $Y$ basis. Set $u_m=v_m=0$.

\begin{proposition}\label{allsides}
For $3\le j\le d$ define
\[
 C_j^x=\langle X_j,(u+v_{>j})^2-v_{<j}^2\rangle
 +\frac{2h_jc_j}{j}v_{j-1}
 -\frac{2h_{j+1}d_{j+1}}{j+1}v_{j+1}.
\]
Define $C_j^y$ by interchanging the two sides. Finite order requires
\[
 \begin{cases}
 C_j^x=0 & u_j\ne0,\\
 C_j^y=0 & v_j\ne0,\\
 C_j^x C_j^y=0 & u_j=v_j=0,
 \end{cases}
 \qquad
 Q=\langle X_m,u^2-v_0^2\rangle+
       \frac{2h_mc_m}{m}v_d+\frac{2d_{m+1}}{m+1}u_d=0 .
\]
\end{proposition}
\begin{proof}
Suppose $v_j=0$. Choose integer lifts of the coefficients of $X_j$ and write $F=X_j+\pi W$ modulo $\pi^2$, so $\deg W\le j+1$. For $i<j$ the eigenvector equations give
\[
 \langle Y_i,W+\tau X_j\rangle
       =\mathbf1_{i=j-1}\,h_j c_j/j .
\]
Indeed only the degree $j-1$ term on the right can contribute at order one. Also $[x^{j+1}]W=\langle y^{j+1},X_j\rangle/((j+1)h_j)=-d_{j+1}/(j+1)$ by the next row. For $j\le d$, twice the second residue of $S_F$ is $\langle X_j,\tau^2\rangle+2\langle W,\tau\rangle$, since the first residue is zero and $\sum F(\widehat x)$ has valuation at least $n-j$. Now $\langle W,u\rangle=0$ by degree, and $\langle W,v_{>j}\rangle$ uses only the displayed leading coefficient of $W$. Eliminating $\langle W,v_{<j}\rangle$ by the lower rows gives $C_j^x$. For $j=m$ the same computation has $\langle W,u\rangle=d_{m+1}u_d/(m+1)$, giving $Q$. Use Theorem~\ref{middlebound} at $m$. At the other indices the first residues are $h_jv_j,h_ju_j$ and the required sum of valuations is at least six, proving all three cases.
\end{proof}

Write $t=u_2$, $z=v_2=-1/(2t)$. Fix these and all coordinates of degree at least three. Given $u_1$, if $v_i u_{i+1}\ne0$ for some $i\ge2$, there is at most one $v_1$ by $C_{i+1}^x$, whose coefficient is $-2h_{i+1}v_i$. If $v_i u_{i+2}\ne0$ and there is no such adjacent pair, then both coordinates at $i+1$ vanish. The other factor $C_{i+1}^y$ has coefficient $2h_{i+2}u_{i+2}$ at $v_1$, so there are at most two choices. Denote these bounds by $K(u,v)$, taking $p$ if neither test applies. The rule with sides switched bounds the number of $u_1$ given $v_1$.

\begin{corollary}\label{strongcount}
At $17$ each regular graph admits at most $74\,994\,976$ normalized phases of finite order.
\end{corollary}
\begin{proof}
Switch axes to put the top coefficient on the $x$ side. Write $D=\deg u$, $E=\deg v_0$ and set $a=p-1$, $P=2p-1$. Our bounds, including both orientations and all $a$ leading choices, are
\[
\begin{array}{r|rrrrr}
 D\backslash E &2&3&4&5&6\\ \midrule
 5&224&17\,408&139\,776&&\\
 6&157\,216&147\,968&4\,882\,944&582\,144&\\
 7&2\,968\,608&2\,793\,984&5\,161\,472&19\,113\,472&39\,029\,760
\end{array}
\]
In each row start by fixing the leading coefficient. Sum over assignments in degrees $3,\ldots,D-1$, giving weight one to an empty position and $a$ to each occupied side, except when solving for a coordinate explicitly. The short program \texttt{higher/count.py} gives these sums.

For $D=7$, $Q=0$ fixes $u_1$ once $t$ is given, by the coefficient $-2u_7$. For $E\le5$, $C_7^x$ gives at most $1+\mathbf1_{E=5}$ choices of $t$ as in Proposition~\ref{nextres}. The second moment fixes $v_1$ except at $B+At=0$, so count at most $K(u,v)+\mathbf1_{E=5}$ low completions.

If $E=6$, the equations $Q=C_7^x=0$ express $u_1,v_1$ respectively as affine functions of $t,z$. In $u_1$ the coefficient of $z$ is $-h_8v_6/u_7$, and in $v_1$ the coefficient of $t$ is $-u_7/(h_7v_6)$. Consequently the diagonal second moment, with coefficients $A+Bz,B+At$, has nonzero extreme Laurent coefficients at $t^{\pm2}$ and gives at most four roots. Moreover $C_6^y$ becomes affine in $t,z$. Indeed
\[
 C_6^y=\langle Y_6,(v_0+u_7X_7)^2-u_{<6}^2\rangle+
             2h_6d_6u_5/6-2h_7c_7u_7/7.
\]
Its $z$ coefficient after substitution depends on the pair $(u_5,v_5)$ through
\[
     2h_6 u_5h_8v_6/u_7-2h_7u_7v_5/v_6.
\]
Here the first contribution uses $-2h_6u_5u_1$ and the second uses $2h_7u_7v_1$, since the coefficient of $z$ in $v_1$ depends on $v_5$ through $-v_5/v_6$. Thus at most two choices of the pair give zero coefficient. Otherwise there are at most two roots. This gives $2a^2P^2(2(P-2)+8)$ in the last column.

For $D=6$, $Q$ fixes $t$ by the coefficient $-2u_6$ and is independent of $z,u_1,v_1$. When $E=5$, $C_6^x$ fixes $v_1$, leaving $K(v,u)$ completions. Otherwise use the $p$ choices on the second moment line. When $E\le3$ first solve $C_6^x$ for $u_4$, as in Corollary~\ref{regularcount}.

For $D=5$, $Q$ fixes $u_3$ by the coefficient $-2u_5$. At $E=4$, $C_5^x$ fixes $v_1$ given $t$. At the exceptional $t$ where $A+Bz=0$, the bound for $u_1$ is two when $v_3=0$ and one otherwise. This gives $2a^2(a+1+a^2)$. At $E=3$, $u_3=0$ and $Q$ has at most two roots in $u_4$ by the nonzero square coefficient. Then $C_5^x$ fixes $z$ and we use the second moment line.

Finally let $D=5$, $E=2$. Then $u_4=0$ and $C_4^x=-h_4z^2\ne0$, so $C_4^y=0$. Use the third residue at $j=5$. With $W$ as in Proposition~\ref{allsides}, twice the second residue already vanishes by degree. At order three the splitting in Corollary~\ref{degreeinterior} gives
\[
 0=\frac{\langle X_5,u^3\rangle}{6}
 +\frac{\langle W,u^2\rangle}{2}
 -\frac{h_5c_5}{10} z^2+\frac{\langle X_5,v_0^3\rangle}{6}.
\]
Indeed the linear $v_0$ term costs at least four, its square contributes through $y^4$ via the eigenvector equation, and lower binomial terms vanish by degree or orthogonality. The $W$ term uses only its fixed top coefficient. The $u_1$ coefficient is $-u_5^2/2$, and the other terms have the form $a_0+a_1t+a_2z^2+a_3z^3+a_4z^2v_1$ by degree. If $u_3\ne0$, $C_3^x=0$ expresses $v_1$ as an affine function of $z$ since the pure $u^2$ term vanishes. The third residue then gives $u_1$ with Laurent exponents in $[-3,1]$. In $C_4^y$ the term $-h_4t^2$ is now unique at the highest exponent, giving at most five roots. If $u_3=0$, $C_4^y$ determines $v_1$ independently of $u_1$ with exponents in $[-1,2]$ and nonzero coefficient at $t^2$ since its $v_1$ coefficient is $2h_5u_5$. Again $u_1$ has exponents in $[-3,1]$. Now the diagonal second moment has exponents in $[-4,3]$ with unique term of degree three from $Atv_1$. This gives at most seven roots, as claimed.
\end{proof}

\section{Separated phases of higher degree}\label{sec:search}

We now return to the degree restrictions of Theorem~\ref{intro17}. We start with an arbitrary prime and then specialize to $17$ for the enumerations.

The next residue formula requires no assumption on the ranks of the smaller blocks. In particular it applies to the singular cases left by the eigenvalue test. Keep $n=p-1$ and write $h=k(k-1)/2$.

\begin{theorem}\label{sepres}
Write $\tau=u(x)+v_0(y)$ with $\deg u=D\ge2$ and $1\le k\le m-1$. In each of the following cases $v(e_k)\ge H_k$ and
\[
              e_k/\pi^{H_k}\equiv c_k\Delta_k\pmod\pi.
\]
\begin{enumerate}
\item If $\deg v_0\le1$ and either $Dk<n$ or $Dk=n$ with $k\ge2$ and $\Delta_{k-1}=0$, then
\[
                 H_k=h+k,\qquad c_k=1/\prod_{a=1}^k a!.
\]
\item Let $E=\deg v_0\ge2$, $1/D+1/E<1$, and let $k$ be divisible by both $D$ and $E$. Suppose
\[
                  k(1+\max(D/E,E/D))<n .
\]
Putting $u_D=[X^D]u$, $v_E=[Y^E]v_0$, we have
\[
 H_k=h+k/D+k/E,\qquad
 c_k=\frac{(-u_D)^{k/D}(-v_E)^{k/E}}
 {(k/D)!\,(k/E)!\prod_{a=0}^{k-1}a!}.
\]
\end{enumerate}
In particular a finite order solution has $\Delta_k=0$ in each case.
\end{theorem}
\begin{proof}
Use the lifts and $g_s$ of Theorem~\ref{interior}. The interpolation works unchanged if $\sigma(0)\ne0$. Let $\mathcal U_{is}$ be the coefficient of $T^i$ in the polynomial of degree at most $n$ interpolating $\widehat x^s w^{u(x)}$ at $T=\widehat x$, and define $\mathcal V$ similarly for $v_0$. Put $C_{ab}=\sum_x\widehat y^a\widehat x^b$ without a phase. Moving $u$ to the row variable by diagonal similarity, the matrix factors through the two Vandermonde matrices with middle factor $\mathcal U\operatorname{diag}(g_s)\mathcal V^t$. Hence
\[
 e_k=\sum_{S,I,J}\left(\prod_{s\in S}g_s\right)
     \det\mathcal U_{I,S}\det\mathcal V_{J,S}\det C_{J,I},
\]
where all three sets have size $k$ in $[0,n]$. For the interpolation coefficients we have
\[
 v(\mathcal U_{is})\ge\max(0,(i-s)/D),\qquad
 \mathcal U_{s+tD,s}/\pi^t\equiv u_D^t/t!\pmod\pi
 \quad(0\le t,\ s+tD\le n).
\]
Indeed the coefficient at order $l$ in the pointwise binomial expansion, reduced modulo $p$, is given by $X^s\binom{u(X)}l$ modulo $X^p-X$, of degree at most $s+lD$. A coefficient vanishing modulo $p$ gains $n$ units of valuation. On the indicated boundary the leading monomial contributes without reduction.

Write $w_I=\sum_{i\in I}i$ and similarly for the other sets. In case (2) the cost in valuation is at least
\[
       (1-1/D-1/E) w_S+w_I/D+w_J/E .
\]
All three weights are at least $h$, so a $C$-minor divisible by $p$ costs at least $h+n>H_k$. For a unit minor, $0\in I$ requires $n\in J$, by the pure power sums, and $0\in J$ requires $n\in I$. If just $I$ contains zero we save at most $k/D$ but spend at least $(n-k)/E>k/D$. Interchanging the indices gives the other case. If both contain zero then both weights are at least $h+n-k+1>h+k$. Consequently the only possible contribution at $H_k$ has
\[
                S=[0,k-1],\qquad I=J=[1,k].
\]
In the determinant on the $u$ side a term can have the boundary weight only when every difference $i-s$ is nonnegative and divisible by $D$. Its residue is therefore the minor on $[1,k]\times[0,k-1]$ of the triangular matrix with entry $[T^{i-s}]\exp(u_DT^D)$, truncated at degree $k$. The inverse on $[0,k]$ replaces $u_D$ by $-u_D$. Taking the cofactor gives $(-1)^k(-u_D)^{k/D}/(k/D)!$. The two signs $(-1)^k$ cancel and the $g_s$ supply the remaining factorials.

In case (1) write $v_0(y)=My+c$. Reindex both axes by $x'=x+M$ so the kernel has phase $u(x'-M)+c$ and graph $\sigma(x'-M)$. This leaves $\Delta_k$ unchanged by triangularity and the pure power sums. Now $\mathcal V$ is the identity, so $J=S$ and the cost is at least $(1-1/D)w_S+w_I/D$. Again we may assume a unit $C$-minor. If both sets contain zero they must both contain $n$, giving cost at least $h+n-k+1>h+k$. If only $I$ contains zero then $n\in S$ and the cost is at least $h+n(1-1/D)>h+k$. If only $S$ contains zero, $n\in I$ and $w_I\ge h+n$. This costs at least $h+n/D\ge h+k$. Equality requires $Dk=n$, $S=[0,k-1]$, $I=[1,k-1]\cup\{n\}$. But expansion of $C_{S,I}$ at row zero gives $(-1)^k\Delta_{k-1}=0$ modulo $p$ in this case. This leaves $S=I=[1,k]$ at the minimum. Here $\mathcal U$ reduces to the identity and the result follows. Finally $H_k\le h+k<km$ in both cases, so finite order forces the residue to vanish.
\end{proof}

\subsection*{A census of cubic phases at seventeen}

\begin{theorem}\label{cubic17}
At $p=17$ suppose that $\tau$ admits a representation $u(x)+v_0(y)$ on the graph $y=\sigma(x)$, where either both degrees are at most three, or one degree is at most four and the other is at most one. Then $U$ has finite order if and only if $\sigma$ is affine and the function $\tau$ has degree at most two.
\end{theorem}
\begin{proof}[Proof by finite enumeration]
The affine graphs are settled by Theorem~\ref{affine}, which tests the degree after substitution. Theorem~\ref{quadratic17} covers two degrees at most two. For the rest we can switch the axes so the larger degree is on the $x$ side. By Lemma~\ref{decorated}, under $(x,y)\mapsto(ax+c,dy+e)$ the new phase equals $ad\tau-aex-cdy$ up to a constant. Thus each of the degree classes below is preserved by the independent affine maps. Translation changes the positive power lists by unit triangular operations plus constants. The constants pair to zero in the range of the minors. Scaling and interchange also preserve the vanishing pattern of the $\Delta_j$.

We require $\Delta_1=0$ by Proposition~\ref{cubic}. The necessary zeros used in the table follow from Theorem~\ref{sepres}. For $(4,\le1)$ first use $k=2,3$, then the boundary $4k=16$ at $k=4$. For $(3,2)$ we use $6(1+3/2)=15<16$. For $(3,\le1)$ the formula also gives $\Delta_5=0$. We omit this extra filter so both one-sided searches can use the same input list. The following graph counts include the identity and precede the choice of phase.
\[
\begin{array}{c|c|r|r}
(\deg u,\deg v_0)&\text{additional zero minors}&
 \text{graph orbits}&\text{oriented nonaffine inputs}\\ \midrule
 (3,\le1)&2,3,4&218\,158&436\,314\\
 (3,2)&6&8\,818\,521&17\,637\,040\\
 (3,3)&3,6&577\,006&577\,005\\
 (4,\le1)&2,3,4&218\,158&436\,314
\end{array}
\]
For unequal degrees both the representative and its inverse are tested. For equal degrees switching simply exchanges the two sets of coefficients.

Here is the graph enumeration. Set $\sigma(0)=0$, $\sigma(1)=1$. Choose the images of $2,\ldots,9$ in $\binom{15}8=6\,435$ ways and join the $8!$ and $7!$ orderings of the two parts by matching opposite contributions to $\Delta_1$, including the contribution at $1$ on the left. Keep the lexicographic minimum among the $544$ lists
\[
       \left(\frac{f(ax+z)-f(z)}{f(a+z)-f(z)}\right)_{x=0}^{16},
       \quad a\ne0,\ z\in\F_{17},\quad f=\sigma,\sigma^{-1}.
\]
These are precisely the normalized images since the second affine map is uniquely determined by the first two values. A partial comparison is used only if all entries up to the first difference are known. If $s$ lists equal the representative its weight is $544/s$ by orbit--stabilizer. Row reduction with leftmost pivots records $\Delta_j\ne0$ exactly when the first $j$ rows have pivot set $[1,j]$. The weights sum to $76\,922\,108\,913$, the count before lexicographic filtering. The $141\,425\,168$ representatives agree with the independent Burnside computation. Of these $92\,560\,579$ have all six minors $\Delta_2,\ldots,\Delta_7$ nonzero. The union of the four rows of the table contains $9\,022\,268$ representatives.

For the cubic families write
\[
 \tau=Ax^3+By^3+Cx^2+Dy^2+Lx+My,\qquad
 M_{ij}=\sum y^ix^j,\quad a=M_{12},\quad b=M_{21}.
\]
Here $A\ne0$. Set $(B,D)=(0,0)$ in the first row, $B=0,D\ne0$ in the second, and $B\ne0$ in the third. The necessary cubic equation is
\[
 2\alpha\beta+ab=0,\qquad
 \alpha=Db+BM_{31},\qquad \beta=Ca+AM_{13}.
\]
Solve for $C$, keeping all choices in the identically zero case. For the last row use $\tau=Ax^4+Bx^3+Cx^2+Lx+My$ with $A\ne0$. Here $\alpha=0$ and $ab=-\Delta_2=0$.

In all four cases write $b_x=xy+\tau=b_x^0+Lx+My$. The first moment vanishes automatically. The next test is
\[
       \tfrac12\sum (b_x^0)^2+L\sum x b_x^0+M\sum y b_x^0=0
\]
since both pure second moments and $\Delta_1$ vanish. Test all points on this line, or the entire plane if the equation is trivial. In the cubic families the third moment is evaluated as a cubic in a parameter on each line. We then require every power sum through degree seven to vanish, which is precisely the first trace test by Lemma~\ref{split}. Finally test the signed counts of Proposition~\ref{bins}.

The columns below count coefficient tuples after the cubic equation before adjoining $L,M$, after the second moment, and after the complete first trace. Different representations of one phase are allowed.
\[
\begin{array}{c|r|r|r}
 \text{degrees}&\text{nonlinear coefficients}&\sum b_x^2=0&
                              v(Tr(H))\ge8\\ \midrule
 (3,\le1)&118\,677\,408&2\,018\,712\,974&283\,994\\
 (3,2)&8\,762\,749\,440&148\,985\,240\,815&21\,072\,543\\
 (3,3)&6\,636\,220\,672&112\,933\,497\,538&15\,995\,682\\
 (4,\le1)&2\,017\,515\,936&34\,311\,483\,095&4\,838\,487
\end{array}
\]
None of the $42\,190\,706$ final tuples has signed counts congruent modulo $17$. This proves the exclusion. The programs are in \texttt{degree17} in the accompanying archive.
\end{proof}

\subsection*{Higher residues at the end of the power basis}

The separated degree test stopped when a minor involving the last column of the power basis could tie the minimum. Keeping this column gives more equations, also on graphs where no interior eigenvalue is available. We give the general calculation and then specialize it to two searches at $17$.

Write $n=p-1$, $h=k(k-1)/2$, $c=\prod_{j=0}^{k-1}j!$ and define the scaled coefficient $E_k=c\,e_k/\pi^h$. Use the unweighted moments $M_{ij}=\sum y^ix^j$ in the residue field, with indices starting at zero. For a set $S$ of $k$ indices put $q(S)=\sum S-h$. We use brackets $[T^l]$ for coefficients of polynomials over $\F_p$ or truncated series.

\begin{theorem}\label{edge}
Assume $\tau=u(x)+v_0(y)$ with $u(0)=v_0(0)=0$ and degrees at most $D,E\ge1$. Fix $l<n$ and let $U_s,V_s$ be the coefficient matrices with columns indexed by $j$,
\[
 (U_s)_{ij}=[X^i]\left(X^ju(X)^s/s!\bmod(X^p-X)\right)
\]
and similarly for $v_0$. Write $U(T)=\sum_{s=0}^l T^s U_s$ and $V(T)=\sum_{s=0}^l T^s V_s$. Up to degree $l$, $E_k$ in the local parameter $\pi$ is obtained by the following rule:
\[
 \sum_{S,I,J} \frac{c\prod_{s\in S}g_s}{\pi^h}
 \left.\left(\det U(T)_{I,S}\det V(T)_{J,S}\right)
 \right|_{T=\log(1+\pi)}\det M_{J,I}.
\]
Here the factors $g_s$ are taken in the valuation ring as before, after the indicated division. Lift coefficients of the other factors to $\Z_p$ before substitution. Here $\log(1+\pi)$ denotes only $\sum_{r=1}^l(-1)^{r-1}\pi^r/r$ in this truncated calculation. The full local logarithm of $w$ is zero and is never used. A term can be omitted if
\[
 q+\left\lceil\frac{(\sum I-h-q)_+}{D}\right\rceil
   +\left\lceil\frac{(\sum J-h-q)_+}{E}\right\rceil>l,\qquad q=q(S).
\]
If both sets avoid zero, the two numerators can be bounded below by $(k-q)_+$. If $0\in J$ and $0\notin I$, use $(n-q)_+$ on the $I$ side. If both contain zero one may use $(n-k+1-q)_+$ on both sides. The analogous rule holds upon interchanging the axes.
\end{theorem}
\begin{proof}
Use the three-minor expansion of Theorem~\ref{sepres}. The Vandermonde inverses are integral, and reduction of interpolation modulo $p$ is interpolation in $\F_p$. Through degree $l<n$, replacing a lift by another lift changes the expansion by terms of valuation at least $n$ after extracting $\pi^h$. On each point the binomial series equals the exponential evaluated at the truncated logarithm modulo $\pi^{l+1}$. This proves the rule. A product in the first determinant of order $b$ can raise the sum of the indices by at most $Db$, since polynomial reduction never increases degree. Apply the same argument to the second determinant. The zero row and column of the unweighted moment matrix are supported at $n$, giving the remaining bounds.
\end{proof}

In the following applications the order being computed is the first one allowed by these bounds. Then only the leading unit $c/\prod_{s\in S}s!$ is needed and $T$ may be replaced by $\pi$. Denote the residue of $E_k/\pi^l$ by $R_{k,l}$ whenever $v(E_k)\ge l$. For a finite order solution it must be zero if $h+l<km$.

\begin{corollary}\label{teeth}
Let $D\ge3$ divide $n$, $\nu=n/D$, $\deg u=D$ and $\deg v_0\le E<D$ with $E\ge1$. For
\[
             1\le k\le m,\qquad k\min(1,1/D+1/E)>\nu,
             \qquad r=\lfloor(k-1)/D\rfloor,
\]
we have $v(E_k)\ge\nu$ and
\[
                R_{k,\nu}=\frac{(-1)^{r+1}}{\nu!}
                  \binom{\nu-1}{r}u_D^\nu\Delta_{k-1}.
\]
In particular finite order requires $\Delta_{k-1}=0$ throughout this range, with no regularity assumption.
\end{corollary}
\begin{proof}
Put $\theta=1/D+1/E$. The cost for two positive sets is at least $q+(k-q)_+\theta\ge k\min(1,\theta)$. For two sets containing zero replace $k$ by $n-k+1$, which is larger. If only $I$ contains zero, the cost is at least $n/E>\nu$. Thus only $J$ can contain zero and $q+(n-q)_+/D\le\nu$ requires $q=0$. At equality $J=S=[0,k-1]$ and $I=[1,k-1]\cup\{n\}$. All increases in degree come from $u_D X^D$. In the leading interpolation minor move column zero to the end and eliminate its first $k-1$ entries. This amounts to taking the coefficient of $X^n$ in
\[
           \exp(u_D X^D)\sum_{a=0}^r(-u_D X^D)^a/a!.
\]
Indeed this product agrees with one through degree $k-1$, and only coefficients through degree $n$ are used. With the column sign the answer is
$(-1)^{k-1}u_D^\nu\sum_{a=0}^r(-1)^a\binom{\nu}{a}/\nu!$.
Expansion of the moment minor at its zero row gives $(-1)^k\Delta_{k-1}$. The partial alternating sum gives the formula. Here $r<\nu$ and $h+\nu<km$, so the prefactor is nonzero and the residue must vanish.
\end{proof}

For the rest of this section $p=17$. Let $D_k(i,j)$ denote the minor of $M$ on rows $1,\ldots,k-1,i$ and columns $1,\ldots,k-1,j$. Let $\mathcal D_k$ be the matrix of these minors with $i,j$ running from $k$ to $8$, so $D_k(k,k)=\Delta_k$. We only use this notation where the index sets are specified or the vector lengths are clear.

\begin{proposition}\label{quarticedge}
Put
\[
 u=Ax^4+Cx^3+Ex^2+Lx,\qquad v_0=By^4+Dy^3+Fy^2+My,
 \qquad A\ne0 .
\]
Here $M$ as a scalar denotes a linear coefficient. Put
\[
 X=(AE+C^2/2,AC,A^2/2)^t,\qquad Y=(BF+D^2/2,BD,B^2/2)^t.
\]
Let $X_k,Y_k$ be the tails indexed by $k,\ldots,8$. Then
\begin{align*}
 R_{3,2}&=(D,B)(D_3(i,j))_{3\le i,j\le4}(C,A)^t,\\
 R_{k,4}&=Y_k^t\mathcal D_k X_k+
              \frac{A^4+B^4}{8}\Delta_{k-1}
              +\mathbf1_{k=6}\frac{AB}{30}\Delta_6,\qquad 6\le k\le8 .
\end{align*}
For $B\ne0$ we also have $R_{4,2}=AB\Delta_4$ and $R_{5,3}=AB\Delta_5/5$. For $B=0$ we have
\[
 R_{4,3}=\frac{CD}{4}\Delta_4
 -A\big((DM+F^2/2)\Delta_4+DF D_4(5,4)+(D^2/2)D_4(6,4)\big).
\]
\end{proposition}
\begin{proof}
First take two positive index sets. The bound is $q+2\lceil(k-q)_+/4\rceil$. For $k=3,4$ at order two, $q=0$, so on each side only column zero changes, to an index from $k$ to $4$, with sign $(-1)^{k-1}$. For $k=5$ at order three only $q=1$ works. The set $S$ is $0,1,2,3,5$ and zero goes to four on both sides. The factorial ratio is $1/5$. When $k=4,B=0$, use degree bounds $4,3$. At order three $q=1$ gives $S=\{0,1,2,4\}$ and zero goes to three on both sides, giving $CD\Delta_4/4$. At $q=0$ the cubic side needs two orders. Replace its column zero by itself minus $T$ times the linear combination of the other columns with coefficients from $v_0$. Its positive part starts with $-T^2v_0^2/2$. The other side contributes $-A$, giving the stated expression.

For $k=6,7,8$ at order four the two positive sets allow $q=0$, and additionally $q=2$ for $k=6$. The latter requires both index sets $1,\ldots,6$ with a single change on each side, forcing $S=\{0,1,2,3,5,6\}$. This gives the term with ratio $4!/6!$. At $q=0$ make the same column subtraction on both sides, now using the entire quartic. The remaining column starts in degree two and contributes the indicated tail of the half square up to the common sign $(-1)^k$. These are the first terms in the formulas.

For just one set containing zero we need $q+\lceil(16-q)_+/4\rceil\le4$, so $q=0$. If it is $J$ we have $J=S=[0,k-1]$ and $I=[1,k-1]\cup\{16\}$. To raise the total weight by $16$ at order four every degree increment must use the top coefficient. In the column containing the power $16$ in the transposed interpolation minor, the cofactor calculation amounts to
\[
 (-1)^{k-1}A^4\big(1/4!-1/3!\big)=(-1)^k A^4/8.
\]
Indeed the displacement from zero to $16$ can be direct or pass through $4$, the only intermediate positive multiple of four below $k$. Expansion of the moment minor at zero supplies $(-1)^k\Delta_{k-1}$. Interchange gives the other term. The bound for two sets containing zero exceeds four for $k\le8$. This proves all the assertions.
\end{proof}

\begin{corollary}\label{quarticmasks}
In the notation of Proposition~\ref{quarticedge} the following are necessary for finite order:
\[
 \begin{array}{c|c}
 \deg v_0&\text{indices of required zero minors}\\ \midrule
 2&4,5,6,7\\
 3&6,7\\
 4&4,5
 \end{array}
\]
\end{corollary}
\begin{proof}
For opposite degree two use $R_{4,3}$ and all three $R_{k,4}$. For degree three use the last two of these. For degree four use $R_{4,2}$ and $R_{5,3}$.
\end{proof}

\subsection*{Quintic residues without a rank hypothesis}

For $u=\sum_{r=1}^5 u_r x^r$, $A=u_5\ne0$, and $v_0=Fy^2+My$, put
\[
 P_i=[x^i]u^2,\quad H_i=[x^i]u^3,\quad W=[x^{16}]u^4 .
\]
Write $\Delta_j(b\leftarrow r)$ for the minor $\Delta_j$ with column $b$ replaced in place by column $r$ of the mixed moment matrix, and define
\[
 T_k=-W\Delta_{k-1}+4\sum_{b=1}^{k-1}H_{16-b}
               \sum_{r=1}^5u_r\Delta_{k-1}(b\leftarrow r).
\]
\begin{proposition}\label{fifthedge}
The following formulas hold on any permutation graph:
\begin{align*}
 R_{4,3}&=-F^2(u_4\Delta_4+A D_4(4,5))/2,\\
 R_{4,4}&=(T_4+\Delta_4)/24\qquad\text{if } F=0,\\
 R_{5,4}&=T_5/24+A(F^2M\Delta_5/2+F^3 D_5(6,5)/6)
                        -u_4 F^2\Delta_5/10,\\
 8R_{k,4}&=W\Delta_{k-1}
      -2\sum_{b=6}^{k-1}P_{16-b}\sum_{r=2}^{10} P_r\Delta_{k-1}(b\leftarrow r)
      +\mathbf1_{k=6}(2/3) A^3 D_5(6,5),\quad 6\le k\le8.
\end{align*}
\end{proposition}
\begin{proof}
For positive sets the lower bound of Theorem~\ref{edge} is
$q+\lceil(k-q)_+/5\rceil+\lceil(k-q)_+/2\rceil$.
At $k=4$ and order three only $q=0$ occurs. Column zero on the first side goes to four or five, while on the second side its entry at four after subtraction is $-F^2/2$. If $F=0$, translate the input by $M$ or keep the linear term in the interpolation. In the latter description the bound is $q+\lceil(k-q)_+/5\rceil+(k-q)_+$, so only $q=4$ enters at order four with both positive lists unchanged, giving $\Delta_4/24$.

At $k=5$ and order four, $q=0$ gives column zero going to five on the first side. On the other side multiply the column system by the truncated inverse exponential in column zero: combine columns $0,\ldots,4$ with coefficients of $1-Tv_0+T^2v_0^2/2$. The positive remainder starts with $T^3v_0^3/6$. For $q=1$ use $S=\{0,1,2,3,5\}$. The two changes into the missing index four give $u_4$ and $-F^2/2$ with identical permutation signs, and the factorial ratio is $1/5$. No other positive lists contribute, including at $k=6,7,8$.

It remains to evaluate the terms using zero. The only possibility through order four has $0\in J,0\notin I$ and $16\in I$. We need $q+\lceil(16-q)_+/5\rceil\le4$, so $q=0$ or $1$ and $J=S$. The interpolation on the $y$ side contributes its constant term. For fixed $S$ we can sum all the $I$-minors by taking the coefficient of the determinant
\[
             \left(\sum_x y^a x^b\exp(Tu(x))\right)_{a,b\in S}.
\]
In fact terms with zero on both sides are above the weight in question. For $q=0$ and $k=4,5$, the corner entry starts at $-T^4 W/24$. The other entries of row zero start at $-T^3 H_{16-b}/6$, while the other entries of column zero start with the moments of $Tu$. Expanding the border gives $T_k/24$ at order four.

For $q=0$, $k\ge6$, subtract $T$ times the combination of columns $1,\ldots,5$ given by $u$. The resulting column uses
\[
             (1-Tu)\exp(Tu)=1-T^2u^2/2-T^3u^3/3-T^4u^4/8+O(T^5).
\]
The corner therefore starts at $T^4W/8$. The remaining row zero entries of order two are $-P_{16-b}/2$ for $b\ge6$ and zero otherwise, giving the replacement sum with the indicated sign. For $q=1$, $S=[0,k-2]\cup\{k\}$, only order three is available. For $k\le5$ the entries of row zero outside the corner have order at least three. For $k\ge7$ the column subtraction still works. At $k=6$ the only second-order entry in row zero occurs at $b=6$, equal to $-A^2/2$. The only new column at order one comes from $u_5=A$. With factorial ratio $1/6$ this gives $A^3 D_5(6,5)/12$. This proves the formulas.
\end{proof}

\subsection*{The quartic and quintic searches}

\begin{theorem}\label{fullquartic17}
Let $p=17$. Suppose $\tau$ admits a representation $u(x)+v_0(y)$ on $y=\sigma(x)$ in which both degrees are at most four, or one is at most five and the other at most two. Then $U$ has finite order if and only if $\sigma$ is affine and $\deg\tau\le2$ after substitution.
\end{theorem}
\begin{proof}[Proof by finite enumeration]
Use Theorems~\ref{affine} and \ref{cubic17} for the affine case and the smaller degree classes. Use the same normalized graph list as in Theorem~\ref{cubic17}, including the test $\Delta_1=0$. Keep both orientations for unequal degrees. We count coefficients, with possible repetitions of a function.

\emph{Quartic side.} Use the letters of Proposition~\ref{quarticedge}. Take $A\ne0$. According to the opposite degree $j=2,3,4$ impose respectively
\[
    B=D=0,\ F\ne0,\qquad B=0,\ D\ne0,\qquad B\ne0 .
\]
The three masks of Corollary~\ref{quarticmasks} give the following counts. The first column includes the identity before choosing the orientation.
\[
\begin{array}{c|r|r|r|r}
j&\text{orbits}&\text{oriented nonaffine}&\text{partial tuples}&
                 \text{nonlinear tuples}\\ \midrule
2&14\,120&28\,238&122\,891\,776&265\,001\,984\\
3&1\,037\,763&2\,075\,524&73\,528\,640&3\,205\,326\,784\\
4&1\,022\,267&1\,022\,266&315\,930\,240&5\,745\,492\,584
\end{array}
\]
Here partial tuples are $(A,B,C,D)$, including also $F$ for $j=2$, after testing $R_{3,2}$ and the equations at $k=7,8$. At $j=3$ also test $k=6$ at this stage, since the coefficient involving $E$ contains $\Delta_6=0$. For each allowed $F$ solve the cubic condition
\[
 2(FM_{21}+DM_{31}+BM_{41})(EM_{12}+CM_{13}+AM_{14})+M_{12}M_{21}=0
\]
for $E$. At $j=3$ require consistency of $R_{4,3}=0$ as a linear equation for $M$, retaining that constraint. At $j=4$ apply $R_{6,4}=0$, which reduces $15\,470\,926\,080$ choices to the last entry of the table. This completes the nonlinear tuples. Throughout, an equation $ax=b$ with $a=0$ retains all values if $b=0$ and none otherwise.

Write $b_x=xy+\tau(x)$. Solve the second power sum for $L,M$ as in Theorem~\ref{cubic17}, with the extra constraint if present. Test the third power sum, the remaining sums through seven and the signed counts. The last two columns give the numbers passing one and two trace tests respectively.
\[
\begin{array}{c|r|r|r|r}
 j&\sum b_x^2=0&\sum b_x^3=0& T_1&T_2\\ \midrule
 2&4\,601\,230\,846&271\,351\,471&644\,005&0\\
 3&14\,737\,484\,872&868\,835\,933&2\,035\,835&0\\
 4&109\,322\,587\,446&6\,441\,252\,953&15\,463\,812&96
\end{array}
\]
The last $96$ choices give six distinct vectors $b_\lambda$, all on the graph
\[
 \sigma=(0,1,2,3,4,7,6,16,12,8,10,11,13,9,5,15,14).
\]
For $\lambda=1,3,8,10,13,15$ they are given by
\[
 b_\lambda=\lambda(0,1,7,1,0,2,13,12,4,10,14,14,10,4,12,13,2).
\]
These are precisely the six survivors of the first two traces in Theorem~\ref{quadratic17}. Indeed, with $y=\sigma(x)$, direct substitution gives
\[
 b_\lambda(x)=xy+\frac{\lambda+3}{2}x^2+(2\lambda+6)y^2
                 +(9-2\lambda)x+\frac{\lambda-1}{2}y .
\]
The multiplicity $16$ has a simple explanation. Put $h(t)=(t-2)^4-16$. We have $h(x)=h(y)$ on the graph, so we can add $s h(x)$ to the first polynomial and subtract $s h(y)$ from the second. Each $s\ne0$ gives two polynomials of degree four.

This accounts for all the representations with zero constant terms. In fact, if $P(x)+Q(y)=0$ with both degrees at most four, the fixed points $0,\ldots,4$ give $Q=-P$. Thus $P$ is constant on the cycle $(5,7,16,14)$. Since $h$ is also constant there, subtracting $([t^4]P)h$ leaves a polynomial of degree at most three taking the same value at four points. It is constant, hence zero if $P(0)=0$.

For a direct check of the third trace, take $b=b_\lambda$ and count ordered triples $i,j,k$ in bins $s$ given by
\[
 b_i+b_j+b_k+(i-j)\sigma(j)+(j-k)\sigma(k)+(k-i)\sigma(i)=s.
\]
If $C_s$ are these counts, put $d_a=\sum_{s=a}^{15}\binom sa(C_s-C_{16})$. The valuation of the third trace before normalization is $\min_{0\le a<16}(a+16v_{17}(d_a))$, since these orders are distinct when finite. For all six vectors the first three valuations are $(8,16,16)$, so the third falls short of the required $24$.

\emph{Quintic side.} Take
\[
 u=A(x^5+ax^4+bx^3+cx^2+dx),\quad A\ne0,\qquad v_0=Fy^2+My .
\]
Use all $2(141\,425\,168-1)$ oriented nonaffine inputs in each of the two branches $F=0$ and $F\ne0$. For $F=0$ require $\Delta_2=0$ by the cubic equation. For $F\ne0$ solve $a\Delta_4+D_4(4,5)=0$. We spell out an efficient way of evaluating the remaining tests of Proposition~\ref{fifthedge}. Set
\[
 w_7=2c+2ab,\quad w_8=2b+a^2,\quad w_9=2a,\quad w_{10}=1,\qquad
 W_0=12ac+6b^2+12a^2b+a^4 .
\]
After division by $A^4$ the three equations at $k=8,7,6$ become
\begin{align*}
 0&=w_8^2\Delta_7-2\sum_{r=8}^{10} w_r
         \big(\Delta_7(6\leftarrow r)+2a\Delta_7(7\leftarrow r)\big),\\
 0&=(W_0-2b^2-4ac)\Delta_6-2\sum_{r=7}^{10}w_r\Delta_6(6\leftarrow r),\\
 0&=(4d+W_0)\Delta_5+\frac{2}{3A}D_5(6,5).
\end{align*}
Indeed $W/A^4=4d+W_0$ and replacements by a different column already present vanish. Thus for each $A,a,b$ the first equation is a test, and the next two are linear in $c$ and $d$ in succession. If $F=0$ also impose $T_4+\Delta_4=T_5=0$. This gives the partial tuples below.

Put $\beta=\sum yu$. Impose the remaining conditions at $k=5$, the cubic equation and the second power sum, the last two in the form
\begin{align*}
 0&=M_{21}(2F\beta+M_{12}),\\
 0&=M_{22}/2+\sum xyu+F(M_{31}+\sum y^2u)+M(M_{21}+\beta).
\end{align*}
Here $\sum u^2=\sum v_0^2=0$ by degree. These are the completed tuples. The remaining tests are the same as above.
\[
\begin{array}{c|r|r|r|r|r}
 &\text{partial}&\text{completed}&\sum b_x^3=0&T_1&T_2\\ \midrule
F=0&620\,504\,860&778\,900\,210&67\,402\,506&192\,217&0\\
 F\ne0&38\,694\,712\,736&45\,647\,811\,757&2\,696\,809\,662&6\,527\,617&0
\end{array}
\]
No quintic tuple survives the second trace. This completes the stated degree classes. The programs, full counts and the quartic vectors are in \texttt{edges}.
\end{proof}

Theorem~\ref{power17} proves part (1) of Theorem~\ref{intro17}. Theorems~\ref{cubic17} and~\ref{fullquartic17}, together with the reductions in their proofs, give parts (2) and (3).

On the $92\,560\,579$ regular orbits the remaining problem involves degrees five through seven in the bases of Proposition~\ref{flag}. The entry $224$ for $(5,2)$ can now be deleted in Corollary~\ref{strongcount}, leaving at most $74\,994\,752$ phases per graph. On the other $48\,864\,589$ orbits Theorem~\ref{signedflags} describes the initial equations, and the preceding searches apply without any rank assumption. These results do not exhaust the unrestricted phases on either set.

\begin{question}\label{q17}
Is $N_{17}=78\,608$?
\end{question}

\section{Near the straight polygon}\label{sec:near}

We now return to arbitrary primes and all normalized pairs. The preceding counts say very little about the size of $N_p$ as $p$ grows. How much does one gain from the trace test alone? By Theorem~\ref{patterns} the answer at height $m$ is particularly simple. The exact proportion left by the test is
\[
 \frac{1}{p^{p-1}}\left(1+(p-1)!+\frac{2p!}{2^m}
                                  +\frac{2p!}{(m+1)!}\right).
\]
Thus the permutation diagonals give the main term. We show that this remains true when the threshold moves a certain distance below $m$.

For $1\le t\le m$ let $\mathcal F_t$ consist of the monic polynomials $F$ of degree $p$ which split over $\F_p$ and satisfy $\deg(F-X^p)\le p-t$. Let $u_a(F)$ be the multiplicity of the root $a$, taken to be zero if $F(a)\ne0$.

\begin{proposition}\label{deficit}
For fixed $\sigma$, the number of normalized phases satisfying $v(Tr(H))\ge t$ is
\[
 (p-1)!\sum_{F\in\mathcal F_t}\prod_{a\in\F_p}\frac{1}{u_a(F)!}
 \le 1+(p-1)!\left(1+\frac{(j+1)p^{2j+2}}{2^t}\right),
\]
where $j=m-t$. Apart from constant and permutation diagonals, the polynomials can be listed using at most $(j+1)p^{2j+2}$ choices of field data, with polynomial work in $p$ for each choice.
\end{proposition}
\begin{proof}
Lemma~\ref{split} gives the degree condition. Count all orderings of the roots of $F$, sum over $F$ and divide by $p$ to normalize the first entry. Translation preserves the trace valuation, so this gives the stated equality.

Remove the constant and permutation diagonals. As in the proof of Theorem~\ref{patterns}, $h=X+F-X^p$ satisfies
\[
 h(h'-1)=QF
\]
for a nonzero polynomial $Q$. Put $d=\deg h$ and write $a$ for its leading coefficient. Since $d<p$, comparison of degrees gives
\[
 m+1\le d\le m+1+j,\qquad e=\deg Q=2d-1-p\le2j.
\]
The leading coefficient of $Q$ is $da^2$.

For each possible $d$, choose $a$, the $e$ lower coefficients of $Q$ and one further field element. Use the equation
\[
 hh'=(1+Q)h+Q(X^p-X)
\]
at degrees $d-1+k$, descending from $k=d-1$ to $0$. On the left the multiplier of $[X^k]h$ is $a(d+k)$, the other contributions being known. On the right every coefficient of $h$ used at this step is known, since $e<d-1$. There is just one index at which $a(d+k)$ vanishes, namely $k=p-d$. Use the additional field element there. Check the full identity and the splitting of $F$ afterwards. This lists all possibilities within the stated bound.

Finally $F$ has at most $d$ distinct roots, since each is a root of $h$. Using $u!\ge2^{u-1}$ for $u\ge1$ gives
\[
 \prod_a u_a(F)!\ge 2^{p-d}\ge2^t.
\]
The two removed cases contribute $1$ and $(p-1)!$, proving the inequality.
\end{proof}

We will use the estimate for a random normalized pair. The probability of a permutation diagonal is
\[
 P_p=\frac{(p-1)!}{p^{p-1}}=\exp(-p+O(\log p))
\]
by Stirling's formula. Fix $0\le\eta<(\log 2)/4$ and let $0\le j\le \eta p/\log p$. The probability of passing the trace test at $t=m-j$ without a permutation diagonal is at most
\[
 p^{1-p}+P_p\exp\left(-\left(\frac{\log2}{2}-2\eta+o(1)\right)p\right).
\]
Indeed $\log((j+1)p^{2j+2}/2^t)\le (2\eta-(\log2)/2+o(1))p$ uniformly in this range. Thus it remains to improve the bound $P_p$ for the permutation diagonals themselves.

\section{Two random permutations}\label{sec:random}

In the permutation diagonal case we can generate $\sigma$ and $b$ as independent uniform permutations of $\F_p$, set $\tau(i)=b_i-i\sigma(i)$, and subtract the first phase at the end. This gives the conditional law of interest, since every normalized permutation diagonal has $p$ translates. A constant shift of the phase multiplies $H$ by a root of unity and preserves all slopes. In fact $Z_R$ itself is unchanged by the shift when $T=0$, by the power sums in $\F_p$.

We study $Z_R$ for these two independent uniform permutations before shifting the phase. It is important to do this before imposing any vanishing conditions. Indeed $\delta$ is itself an entry of $Z_R$, and imposing $\delta=0$ would change its distribution.

Throughout this section fix $0<\alpha<1/\sqrt2$ and take
\[
 R=\left[\alpha\sqrt{\frac{p\log\log p}{\log p}}\right].
\]
The total variation distance of two probability measures on a finite set is the maximum difference in absolute value between their probabilities of the same event.

\begin{lemma}\label{permanent}
For a complex $p\times p$ matrix $M$ and a uniform permutation $\sigma$ we have
\[
 \left|E\left(\prod_i M_{i,\sigma(i)}\right)\right|
 =\frac{|{\rm per}(M)|}{p!}\le\frac{\|M\|^p}{p!},
\]
where the norm is the Euclidean operator norm.
\end{lemma}
\begin{proof}
The equality is the definition of the permanent. In $(\C^p)^{\otimes p}$ let $\xi$ be the sum of the $p!$ elementary tensors obtained by permuting the $p$ distinct standard basis vectors, divided by $\sqrt{p!}$. These tensors are orthonormal. Expanding $\xi^* M^{\otimes p}\xi$ gives the permanent, since every permutation in the product occurs $p!$ times. Taking norms gives the inequality.
\end{proof}

The mixed moments of $\sigma$ alone are covered by \cite[Proposition 7.1]{newton}. We first specify the range where that estimate gives the precision we need, and then use Lemma~\ref{permanent} for the entries contributed by $b$.

\begin{proposition}\label{mixed}
The law of $B_R$ is at total variation distance $O(\exp(-\kappa p))$ from the uniform law on $M_R(\F_p)$ for some $\kappa>0$ depending on $\alpha$.
\end{proposition}
\begin{proof}
By \cite[Proposition 7.1]{newton}, for every event $\mathcal E$ one has
\[
 \left|\Pr(B_R\in\mathcal E)-\frac{\#\mathcal E}{p^{R^2}}\right|
 \le p^{R^2/2}\frac{(Rp+(R-1)p\sqrt p)^{p/2}}{p!}.
\]
Using $p!\ge(p/e)^p$, the logarithm of the last bound is at most
\[
 \left(\frac{\alpha^2}{2}-\frac14\right)p\log\log p
 +\frac14p\log\log\log p+O_\alpha(p).
\]
The leading coefficient is negative, which proves the assertion.
\end{proof}

It remains to add the $2R+1$ entries in the first row and column of $Z_R$. The corner seems to be quadratic in the second permutation. However $\sum_i b_i^2=0$ in $\F_p$, so it too gives a linear statistic once $\sigma$ is fixed.

\begin{theorem}\label{uniform}
For independent uniform permutations $\sigma,b$ of $\F_p$, form $Z_R$ with $\tau(i)=b_i-i\sigma(i)$. Its law is at total variation distance $O(\exp(-\kappa p))$ from the uniform law on $M_{R+1}(\F_p)$ for some $\kappa>0$ depending on $\alpha$.
\end{theorem}
\begin{proof}
Condition on $\sigma$. Up to an additive constant every nonzero frequency for the additional entries gives an exponent of the form
\[
 \sum_i b_i L(i,\sigma(i)),\qquad L(u,v)=f(u)+g(v)+a uv,
\]
where $f,g$ have zero constant terms and degree at most $R$, and $(f,g,a)\ne0$.

We first show that, except for a set of permutations $\sigma$ of exponentially small probability, every one of these lists $L(i,\sigma(i))$ has maximum multiplicity less than $p/16$. If $g=a=0$ this follows from the degree of $f$. Otherwise at most one row $i$ makes $L(i,v)$ constant in $v$. For a fixed target and $k=[p/16]-1$ specified nonconstant rows, the probability of hitting this target on all of them is at most
\[
 \frac{R^k}{p(p-1)\cdots(p-k+1)}.
\]
Indeed there are at most $R$ eligible values in each row, and the values of $\sigma$ on the rows form an ordered sample without replacement. Summing over the row choices, targets and polynomials bounds the exceptional probability by $p^{2R+2}R^k/k!$. This is exponentially small, since $k$ is proportional to $p$ and $R=O(\sqrt p)$.

For every remaining $\sigma$ the matrix $(w^{yL(i,\sigma(i))})_{i,y}$ has squared norm at most $p^2/16$. Its distinct Fourier rows are orthogonal, of squared length $p$, and no row occurs more than $p/16$ times. Lemma~\ref{permanent} now bounds each nontrivial conditional Fourier coefficient by
\[
 \frac{(p/4)^p}{p!}\le(e/4)^p.
\]
By Fourier inversion, summing over the $p^{2R+1}$ possible values of the border gives an exponentially small total error, since $R\log p=o(p)$. Averaging over $\sigma$, we may therefore replace the border by an independent uniform vector with this error. Finally replace $B_R$ by an independent uniform matrix using Proposition~\ref{mixed}.
\end{proof}

\section{The probability of finite order}\label{sec:prob}

For a uniform square matrix over $\F_p$, singularity of successive leading squares is a dependent sequence of events. We need an upper bound for the probability of an uninterrupted sequence of such events. The size of the kernel provides a useful weight.

\begin{lemma}\label{kernel}
For $R\ge2$, a uniform matrix in $M_{R+1}(\F_p)$ has all its leading squares of sizes $3,\ldots,R+1$ singular with probability at most $2(4/p)^{R-2}$.
\end{lemma}
\begin{proof}
Let $d$ be the nullity at a given size. Conditional on the square already exposed, reduce it to an identity block and a zero block by invertible row and column operations. The next row and column are still independent and uniform. After eliminating the identity block, the part which determines the new nullity $d'$ is
\[
 \begin{pmatrix}0_{d\times d}&u\\v^t&a\end{pmatrix},
\]
where $u,v$ and the scalar $a$ are independent and uniform. In fact elimination only translates the new corner after the row and column have been chosen.

When $d\ge1$ and both vectors are nonzero, the nullity drops by $1$. When exactly one is zero it stays the same. When both are zero it increases by $1$ only if $a=0$. Consequently
\[
 \frac{E(p^{d'}\mid d)}{p^d}\le p^{-1}+2p^{-d}+p\,p^{-2d-1}\le\frac4p.
\]
Here the middle term bounds the probability that at least one vector is zero. At size $3$ the expected kernel size is $1+(p^3-1)p^{-3}<2$, by counting the zero vector and each possible nonzero vector. Give the sequence weight zero as soon as a nonsingular square occurs, starting at size $3$. Iterating the estimate $R-2$ times bounds the expected final weight, which dominates the required probability.
\end{proof}

We can now combine the arithmetic information from the first two coefficients with the distribution of the larger moment matrices.

\begin{theorem}\label{rarity}
Let $s_1$ be the smallest slope for a uniformly chosen normalized pair. Fix $0<c<1/\sqrt2$ and $0\le\eta<(\log2)/4$. Then
\[
 \Pr(s_1\ge m-j)\le \exp\big(-p-c\sqrt{p\log p\log\log p}\big)
\]
uniformly for integers $0\le j\le\eta p/\log p$ and all sufficiently large primes $p$.
\end{theorem}
\begin{proof}
Put $t=m-j$. The event implies $v(Tr(H))\ge t$, so Section~\ref{sec:near} bounds its contribution outside the permutation diagonals by $p^{1-p}+P_p\exp(-\kappa_1p)$ for some $\kappa_1>0$.

Condition now on a permutation diagonal. By the observation at the beginning of Section~\ref{sec:random} we can work with two independent permutations, without fixing their initial entries. Choose $c<\alpha<1/\sqrt2$ and $R$ as in Section~\ref{sec:random}. For large $p$ we have $t\ge2$ and $kt>h_k+2$ for $3\le k\le R+1$, since $R=o(p)$ and $t/p\to1/2$ uniformly. Proposition~\ref{singular} forces all the indicated leading squares to be singular. We need only this necessary condition, and may drop the further restriction $\delta=0$.

By Theorem~\ref{uniform} and Lemma~\ref{kernel}, the conditional probability is thus bounded by
\[
 2(4/p)^{R-2}+O(\exp(-\kappa p)).
\]
Multiply by $P_p=\exp(-p+O(\log p))$ and add the contribution outside the permutation diagonals. Since
\[
 (R-2)\log(p/4)=(\alpha+o(1))\sqrt{p\log p\log\log p}
\]
and $\alpha>c$, this proves the estimate.
\end{proof}

This proves Theorem~\ref{introprob}. In particular the straight polygon has probability $N_p/(p!\,p^{p-1})$. The bounds leave a large gap. For instance, the contribution of the Clifford group alone has logarithm $-2p\log p+O(p)$, whereas the upper bound has logarithm $-p+o(p)$.

\begin{question}\label{qgrowth}
What is the order of growth of $\log N_p$? In particular, is $N_p$ bounded by a fixed power of $p$?
\end{question}

At $7$ the $3\,528$ examples of Legendre type lie outside both the Clifford and power families. At $11$ every nonaffine permutation supporting finite order has exactly one normalized phase giving it. This suggests a second question which concerns a single permutation at a time.

\begin{question}\label{qphases}
For which primes $p$ can a nonaffine permutation support more than one normalized phase giving finite order?
\end{question}

At $7$ the representative $(0,1,2,4,6,5,3)$ supports $6$ such phases. At $13$ there are no exotic pairs. At $17$ even one such phase would produce an orbit of $147\,968$ pairs, by Theorem~\ref{seventeen}.

\section*{Code and Reproducibility}

The manuscript, its \LaTeX{} source, code, and reference outputs are archived on Zenodo at \mbox{\href{https://doi.org/10.5281/zenodo.25665560}{\nolinkurl{10.5281/zenodo.25665560}}}.

The accompanying \texttt{code/} directory contains the programs, run scripts and reference outputs. Run all commands from that directory. Use \texttt{sh check.sh quick} for checks using the saved data. Run \texttt{sh check.sh full} for the full CPU enumerations, including verification of the saved CUDA representatives. Rebuilding the quadratic list requires the separate command \texttt{sh quad17/gpu.sh} with the CUDA toolkit and a compatible NVIDIA device. The CPU code uses C++17 and Python 3. The folder \texttt{p11} gives the census through $11$. In \texttt{p13} the programs recompute $10\,008$ orbits by the triangular method and $18$ directly, then compare all $10\,026$ rows with \texttt{p13/counts.txt}. The folder \texttt{p17} treats the two symmetries and counts permutation orbits.

The command \texttt{sh check.sh quick} checks the periods at $11$ and all stored totals at $13$, recomputing $37$ triangular orbits. It skips the long enumerations. Both commands test all $75\,000$ normalized pairs at $5$ directly. We use the linear term for the first trace and count ordered pairs for the second. Exactly $500$ pass both tests. Separately, of the $75\,000$ symmetric matrices at $5$, exactly $3\,000$ have finite order after normalization.

The directory \texttt{power17} includes a polynomial check of the three truncated identities, direct comparisons with minors, and the full enumeration by power and diagonal type. In \texttt{quad17}, the archived CUDA calculation was run on an NVIDIA GeForce RTX 3050 Laptop GPU using CUDA 12.9. The integer kernels join the two partial moment tables, test the fourth and fifth determinants by expansion, then locate the remaining nonsingular leading blocks by tracking leftmost pivot columns. The host checks the table and buffer capacities and selects canonical representatives. The CPU reader checks the saved list and performs all phase tests. A separate test in \texttt{quad17/residue.py} computes characteristic coefficients by closed walks on $48$ kernels in six characteristics and compares their residues with Theorem~\ref{quadcrit}. The coverage check verifies the orbit weights against the GPU total. Regenerating the list checks the enumeration itself.

The command \texttt{sh degree17/gpu.sh} regenerates the full graph histogram and the three CUDA computations in the proof of Theorem~\ref{cubic17}. The same GPU model and toolkit were used. The $17$-byte records of the intermediate list are sorted within each batch of eight image sets. The archive supplies their SHA-256 digest, all $64$ histogram rows and the first $64$ records. For this sample \texttt{degree17/direct.cpp} recomputes the relevant minors by the permutation formula and loops over every pair $L,M$ without solving the line equation. The CPU checks use this sample, the full count identities and independent tests of Theorem~\ref{sepres} by walks. They do not replace the exhaustive GPU runs. The directory \texttt{flags} tests the simultaneous bases at $13$ and the eigenvector expansions and the phase bound at $17$.

The directory \texttt{higher} gives the count of Corollary~\ref{strongcount} and checks the eigenvector calculations. In particular \texttt{higher/lift.py} works in the cyclotomic ring modulo $17^{10}$, including the carry at order $16$. It solves the two normalized eigenline systems through precision $18$ on eight sample inputs and checks the norm defect through precision $36$. The command \texttt{sh edges/gpu.sh} rebuilds both searches of Theorem~\ref{fullquartic17} on a CUDA device. We used the same GPU and toolkit as for the preceding runs. For the quartics the union of the masks gives $2\,045\,910$ representatives. The second run streams all graph representatives through the quintic tests in both orientations. The quick CPU checks compare the two histograms with the preceding one, test $136$ instances of Corollary~\ref{teeth} in five characteristics and $128$ quartic and $120$ quintic residue formulas by independent integer walk counts, and check the full list of quartic survivors through the first failing trace. The reference outputs and scripts distinguish verification of the last step from regeneration of the graph and coefficient counts.

There is an independent check of Theorem~\ref{affine} in \texttt{affine.cpp}. For any permutation, the Newton identities and reflection used in Proposition~\ref{period} give
\[
           s_1=\min\left(m,\min_{1\le k\le m}\frac{v(t_k)}{k}\right).
\]
Indeed for a threshold $s\le m$ the bounds $v(t_k)\ge ks$ and $v(e_k)\ge ks$ are equivalent through $m$, and the latter imply the bounds for all remaining coefficients. The program compares walk counts with degrees computed by forward differences at $0$. For a nonzero polynomial of degree less than $p$, the index of the last nonzero difference gives the degree since $1!,\ldots,(p-1)!$ are units. It tests all normalized phases for the identity at $5,7$ and $32$ samples of each positive degree with affine permutations at $11,13,17$.

The comparisons use exact arithmetic. At $17$ the walk counts through length $8$ are at most $17^8$, and the coefficients in Lemma~\ref{height} have absolute value at most $2^{17}17^8$, within the range of signed $64$-bit integers.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of this manuscript.

\end{document}